\documentclass[11pt,a4paper]{article}

\usepackage[
  a4paper,
  top=1in,
  bottom=1in,
  left=1.1in,
  right=1.1in
]{geometry}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{caption}
\usepackage{enumitem}
\usepackage{float}
\usepackage{setspace}
\usepackage{xcolor}
\usepackage[normalem]{ulem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,bending,calc}

\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{xurl}

\usepackage{fancyhdr}
\usepackage{titlesec}

\setlist[enumerate]{
  leftmargin=*,
  itemsep=0.35em,
  topsep=0.4em
}
\setlist[itemize]{
  leftmargin=*,
  itemsep=0.25em,
  topsep=0.4em
}

\titleformat{\section}
  {\normalfont\large\bfseries}
  {\thesection.}{0.6em}{}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries}
  {\thesubsection}{0.6em}{}
\titleformat{\subsubsection}
  {\normalfont\normalsize\itshape}
  {\thesubsubsection}{0.6em}{}

\titlespacing*{\section}{0pt}{2.0ex plus 0.5ex minus 0.2ex}{1.0ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus 0.4ex minus 0.2ex}{0.7ex}
\titlespacing*{\subsubsection}{0pt}{1.2ex plus 0.3ex minus 0.2ex}{0.5ex}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{example}[definition]{Example}
\theoremstyle{plain}
\newtheorem{lemma}[definition]{Lemma}

\newtheorem{proposition}[definition]{Proposition}
\newtheorem{theorem}[definition]{Theorem}
\newtheorem{corollary}[definition]{Corollary}
\theoremstyle{remark}

\hypersetup{
  pdftitle={Combined Elimination for Goldbach Conjecture},
  pdfauthor={Min Min Oo Oo},
  pdfsubject={Odd Composite Elimination and Pair Elimination in Goldbach-pair counting},
  hidelinks
}

\date{}

\begin{document}

\title{Combined Elimination for Goldbach Conjecture}

\author{
Min Min Oo Oo\\
Independent Researcher, Myanmar\\
\texttt{minminoo192724@gmail.com}
}

\date{}

\maketitle
\begin{abstract}
This paper presents a proposed framework for studying the Goldbach conjecture through two complementary elimination procedures: Odd Composite Elimination (OCE) and Pair Elimination (PE). The OCE procedure identifies and removes odd composite numbers from the interval \(3\leq n\leq N-3\) by using arithmetic sequences associated with odd prime divisors. The proposed total count is organized through the inclusion--exclusion principle to account for overlaps among these sequences.

The PE procedure considers the complementary positions \(N-n\) associated with the odd composite sequences and removes candidate positions that cannot form valid Goldbach pairs. The paper then introduces Combined Elimination (CE), in which overlaps between OCE and PE are considered according to the position of the midpoint \(N/2\). The resulting expressions are used to formulate proposed estimates for the number of Goldbach pairs.

The paper also studies the reflection mapping \(R_N(n)=N-n\) on the odd integers in the interval and defines the set \(G_N\) of positions for which both a number and its complement are prime. This set is symmetric about \(N/2\), and its non-emptiness is equivalent to the existence of a Goldbach pair in the interval. A product-based expression involving odd primes below \(\sqrt N\) is proposed as an asymptotic estimate, together with a further estimate of order \(\sqrt N/4\).

The product estimate and the elimination formulas are presented as proposed calculations; the error terms and the required inequalities have not yet been controlled sufficiently to establish a rigorous lower bound for every even integer \(N\). In particular, the symmetry of \(G_N\) does not by itself establish that \(G_N\) is nonempty. The framework therefore provides a proposed approach to the Goldbach conjecture, rather than a proof of it.
\end{abstract}

\section{Introduction}

The Goldbach conjecture states that every even integer greater than 2 can be expressed as the sum of two prime numbers. Despite its simple formulation, it remains an unsolved problem in number theory.

This paper proposes an alternative approach based on two complementary processes: Odd Composite Elimination (OCE) and Pair Elimination (PE). OCE systematically identifies odd composite numbers using arithmetic sequences generated by odd prime divisors, while PE removes candidates whose complementary numbers cannot form valid Goldbach pairs.

To avoid multiple counting of excluded numbers, the inclusion--exclusion principle is applied to account for intersections among elimination sequences, including higher-order overlaps.

By combining these processes, the study develops a lower-bound framework for estimating the number of Goldbach pairs for an even integer $N$. Its main objective is to investigate whether a positive lower bound that increases with $N$ can be rigorously established through the proposed elimination method and a product-based mathematical expression.

The paper is organized as follows. The first part introduces the notation and the arithmetic sequences used in the elimination procedures, followed by the OCE, PE, and CE calculations. The next part develops the Goldbach-pair counting framework and the reflection-symmetry formulation. The subsequent sections examine the proposed upper- and lower-bound estimates and the application of the Pigeonhole Principle to small even integers. The paper concludes with a discussion of the remaining requirements and references.

\section{Odd Composite Number}
\begin{definition}[Odd composite numbers] Odd composite numbers can be calculated as follows:
\[OC_{p} = p + 2pr_{p}\ \left( p = \text{prime,}r_{p} \geq 1 \right)\]
\end{definition}

\section{Odd Composite Elimination (OCE)}

\begin{figure}[htbp]
    \centering
    \includegraphics[width=\textwidth, keepaspectratio]{OCE1.png}
    \caption{Odd Composite Elimination (OCE)}
    \label{fig:oce1}
\end{figure}

Odd composite Elimination is the process of eliminating odd composites between 3 and N-3.
\begin{example}[Odd composite sequences]
For example
\[{OC}_{3} = 3 + 6r_{3},\left\{ 9,15,21,\ldots \right\}\]
\[{OC}_{5} = 5 + 10r_{5},\left\{ 15,25,35,\ldots \right\}\]
\[{OC}_{7} = 7 + 14r_{7},\left\{ 21,35,49,\ldots \right\}\]
\end{example}
Therefore, the number of odd composite integers removed up to \(N-3\) can be calculated as follows.
\[\begin{aligned}r_3 &= \left\lfloor \frac{N-3-3}{6} \right\rfloor,\quad
r_5 &= \left\lfloor \frac{N-3-5}{10} \right\rfloor,\quad
r_7 &= \left\lfloor \frac{N-3-7}{14} \right\rfloor,\quad
r_p &= \left\lfloor \frac{N-p}{2p} \right\rfloor.
\end{aligned}\]
Thus, for odd primes between \(3\) and \(\sqrt{N}\), the total number of exclusions across the corresponding sequences is expressed as follows:
\[{OCE}_{p} = r_{3} + r_{5} + r_{7} + \ldots + r_{p}\]\[{OCE}_{p} = \left\lfloor \frac{N-3 - 3}{6} \right\rfloor + \left\lfloor \frac{N -3- 5}{10} \right\rfloor + \left\lfloor \frac{N -3- 7}{14} \right\rfloor + \ldots + \left\lfloor \frac{N -3- p}{2p} \right\rfloor\]\[{OCE}_{p} = \sum_{\begin{matrix}3 \leq p \leq \sqrt{N} \\p = prime \\\end{matrix}}^{}\left\lfloor \frac{N -3- p}{2p} \right\rfloor\]
Because the preceding total counts numbers that may occur in two sequences more than once, the corresponding pairwise overlaps must be subtracted.
\[{OCE}_{p_{1},p_{2}} = - \sum_{\begin{matrix}3 \leq p_{1} < p_{2} \leq \sqrt{N} \\p = prime \\\end{matrix}}^{}\left\lfloor \frac{N-3 + p_{1}p_{2}}{2p_{1}p_{2}} \right\rfloor\]
After the pairwise overlaps have been subtracted, numbers belonging to three sequences have also been subtracted more than required; these triple overlaps must therefore be added back.
\[{OCE}_{p_{1},p_{2},p_{3}} = + \sum_{\begin{matrix}3 \leq p_{1} < p_{2} < p_{3} \leq \sqrt{N} \\p = prime \\\end{matrix}}^{}\left\lfloor \frac{N -3+ p_{1}p_{2}p_{3}}{2p_{1}p_{2}p_{3}} \right\rfloor\]
Therefore, the addition and subtraction of the overlapping terms up to General p\_k can be calculated as follows.
\[{OCE}_{p_{1},p_{2},\ldots p_{k}} = ( - 1)^{k+1}\sum_{\begin{matrix}3 \leq p_{1} < p_{2} < \ldots < p_{k} \leq \sqrt{N} \\p = prime \\\end{matrix}}^{}\left\lfloor \frac{N-3 + \prod_{i}^{k}p_{i}}{2\prod_{i}^{k}p_{i}} \right\rfloor\]
\begin{proposition}[Total odd composite elimination]
Therefore,the total odd composite elimination can be calculated as follows.
\[
\resizebox{\textwidth}{!}{$\displaystyle
\begin{aligned}
OCE_{\text{total}}
={}&
\sum_{\substack{3\le p\le\sqrt N\\p\in\mathbb P}}
\left\lfloor\frac{N-3-p}{2p}\right\rfloor
&-\sum_{\substack{3\le p_1<p_2\le\sqrt N\\p_i\in\mathbb P}}
\left\lfloor\frac{N-3+p_1p_2}{2p_1p_2}\right\rfloor
&+\sum_{\substack{3\le p_1<p_2<p_3\le\sqrt N\\p_i\in\mathbb P}}
\left\lfloor\frac{N-3+p_1p_2p_3}{2p_1p_2p_3}\right\rfloor
&-\cdots
&+(-1)^{k+1}
\sum_{\substack{3\le p_1<\cdots<p_k\le\sqrt N\\p_i\in\mathbb P}}
\left\lfloor
\frac{N-3+\prod_{i=1}^kp_i}{2\prod_{i=1}^kp_i}
\right\rfloor .
\end{aligned}
$}
\]
\end{proposition}
\begin{proposition}[Prime Counting Function]
The above \(OCE_{\mathrm{total}}\) is intended for the
Goldbach conjecture and is therefore calculated only
up to \(N-3\). The present calculation, however, aims
to determine the number of primes less than \(N\);
therefore, its endpoint is \(N\).
Let N be an even integer. The total number of
prime numbers not exceeding \(N\) is expressed by

\[
\resizebox{\textwidth}{!}{$\displaystyle
\pi(N)=\frac{N}{2}
-\sum_{\substack{3\leq p\leq\sqrt N\\p\in\mathbb P}}
\left\lfloor\frac{N-p}{2p}\right\rfloor
+\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\p_i\in\mathbb P}}
\left\lfloor\frac{N+p_1p_2}{2p_1p_2}\right\rfloor
-\sum_{\substack{3\leq p_1<p_2<p_3\leq\sqrt N\\p_i\in\mathbb P}}
\left\lfloor\frac{N+p_1p_2p_3}{2p_1p_2p_3}\right\rfloor
+\cdots+(-1)^k
\sum_{\substack{3\leq p_1<\cdots<p_k\leq\sqrt N\\p_i\in\mathbb P}}
\left\lfloor\frac{N+\prod_{i=1}^{k}p_i}{2\prod_{i=1}^{k}p_i}\right\rfloor
$}
\]

Here, \(\mathbb P\) denotes the set of prime numbers, and
\(p_1,\ldots,p_k\) are distinct odd primes not exceeding
\(\sqrt N\). The alternating sums follow the
inclusion-exclusion principle.

\[
\lfloor x\rfloor=x+O.
\]

\[
\left\lfloor\frac{N-p}{2p}\right\rfloor
=\frac{N}{2p}-\frac12+O(1).
\]

\[
\left\lfloor
\frac{N+\prod_{i=1}^{j}p_i}
{2\prod_{i=1}^{j}p_i}
\right\rfloor
=\frac{N}{2\prod_{i=1}^{j}p_i}
+\frac12+O(j).
\]
\[
\boxed{
O(N)=O(1)+O(2)+O(3)+\cdots+O(j)
}
\]
\[
\resizebox{\textwidth}{!}{$\displaystyle
\pi(N)=\frac{N}{2}
-\sum_p\left(\frac{N}{2p}-\frac12\right)
+\sum_{p_1<p_2}\left(\frac{N}{2p_1p_2}+\frac12\right)
-\sum_{p_1<p_2<p_3}\left(\frac{N}{2p_1p_2p_3}+\frac12\right)
+\cdots+(-1)^k\sum_{p_1<\cdots<p_k}\left(\frac{N}{2\prod_{i=1}^{k}p_i}+\frac12\right)+O(N)
$}
\]

\[
\resizebox{\textwidth}{!}{$\displaystyle
\begin{aligned}
\pi(N)
={}&\frac{N}{2}
\left[
1-\sum_p\frac1p
+\sum_{p_1<p_2}\frac1{p_1p_2}
-\sum_{p_1<p_2<p_3}\frac1{p_1p_2p_3}
+\cdots
\right]
&+\frac12\left[
\sum_p1
+\sum_{p_1<p_2}1
-\sum_{p_1<p_2<p_3}1
+\cdots
\right]+O(N).
\end{aligned}
$}
\]

\[
\frac{N}{2}
\left[
1-\sum_p\frac1p
+\sum_{p_1<p_2}\frac1{p_1p_2}
-\cdots
\right]
=
\frac{N}{2}
\prod_{\substack{3\leq p\leq\sqrt N\\p\in\mathbb P}}
\left(1-\frac1p\right).
\]

\[
R(N)=\frac12\left[
\sum_p1+\sum_{p_1<p_2}1
-\sum_{p_1<p_2<p_3}1+\cdots
\right].
\]
\[
\boxed{
\pi(N)=
\frac{N}{2}
\prod_{\substack{3\leq p\leq\sqrt N\\p\in\mathbb P}}
\left(1-\frac1p\right)
+R(N)+O(N)
\sim\frac{N}{\ln N}}
\]
\end{proposition}
\section{Pair Elimination (PE)}

\begin{figure}[htbp]
    \centering
    \includegraphics[width=\textwidth, keepaspectratio]{PE1.png}
    \caption{Pair Elimination (PE)}
    \label{fig:pe1}
\end{figure}

\paragraph{Definition.}
The Pair Elimination (PE)
\[
PE_p = N - \left[p + 2pr_p\right],
\quad
(N = \text{even integer greater than } 2,\ 
p = \text{prime},\ r_p \geq 1).
\]

The Pair Elimination (PE) method eliminates a potential Goldbach pair by identifying an odd composite number of the form \(p+2pr_p\) and its corresponding complementary value relative to the even integer \(N\). Since an odd composite number cannot be a prime, the pair consisting of \(p+2pr_p\) and \(N-(p+2pr_p)\) cannot constitute a valid Goldbach pair. This elimination process is used to identify and exclude invalid candidate pairs from the set of possible Goldbach representations of \(N\).
Since Pair Elimination (PE) is the reverse counterpart of Odd Composite Elimination (OCE), both elimination processes are equivalent in terms of their corresponding positions and quantities. Consequently, the total Pair Elimination $(PE_{total})$ is equal to the total Odd Composite Elimination $(OCE_{total})$.

\[
PE_{total} = OCE_{total}
\]
\section{Combined Elimination (CE)}

\begin{definition}
Combined Elimination (CE) is the process of jointly eliminating the odd composite sequences and their corresponding Pair Elimination (PE) sequences as a unified set. The relationship between Odd Composite Elimination (OCE) and Pair Elimination (PE) depends on the position of \(N/2\) relative to the corresponding odd composite sequences. Specifically, OCE and PE overlap if \(N/2\) belongs to the corresponding odd composite sequence or lies within the midpoint interval of the corresponding odd composites. Otherwise, OCE and PE do not overlap. Therefore, the combined elimination process must be examined according to these two conditions and their complementary case.

\end{definition}

\subsection{Self-Overlap between Odd Composite
Elimination and the Corresponding Pair Elimination}

\begin{lemma}[Self-Overlap Conditions for OCE and PE]
The Odd Composite Elimination (OCE) sequence and
its corresponding Pair Elimination (PE) sequence,
both generated by the same prime \(p\), are
identical in reverse order.

Since the two sequences are equally spaced and
identical in reverse order, their self-overlap
patterns can occur in one of the following
two configurations:

\begin{enumerate}
    \item \(N/2\) belongs to the corresponding
    odd composite sequence, which occurs when
    \[
    N=2p(2n+1),
    \]
    where \(n\) is a positive integer.

    \item \(N/2\) lies exactly at the midpoint
    between two consecutive positions in the
    corresponding odd composite sequence, which
    occurs when
    \[
    N=4p(n+1),
    \]
    where \(n\) is a positive integer.
\end{enumerate}

Equivalently, these two configurations are
characterized by
\[
\left\{\frac{N-2p}{4p}\right\}
=
\begin{cases}
0, & \text{if } N/2 \text{ belongs to the sequence},\\[6pt]
\dfrac{1}{2}, & \text{if } N/2 \text{ is at an interval midpoint}.
\end{cases}
\]

In all other cases, the OCE and its corresponding
PE sequence do not exhibit self-overlap.
\end{lemma}

\begin{proof}
Let \(M=N/2\) denote the common midpoint of the
interval under consideration.

By construction, the OCE sequence consists of
equally spaced positions with a common difference
of \(2p\). Its corresponding PE sequence is
obtained by reversing the order of the OCE
sequence about \(M\).

Consequently, the two sequences have identical
spacing and inverse orientations.

When these two sequences are superimposed,
their relative alignment is determined by the
position of the common midpoint \(M\) with
respect to the equally spaced positions.

There are exactly two possible configurations
for this midpoint:

\medskip
\noindent
\textbf{Case 1: Midpoint Membership.}

In this case, there exists a positive integer
\(n\) such that
\[
\frac{M-p}{2p}=n.
\]

Substituting \(M=N/2\), we obtain
\[
\frac{N/2-p}{2p}=n.
\]

Therefore,
\[
\frac{N}{2p}=2n+1,
\]
which gives
\[
\boxed{N=2p(2n+1).}
\]

Equivalently,
\[
\left\{\frac{N-2p}{4p}\right\}=0.
\]

Thus, \(N/2\) belongs to the corresponding
odd composite sequence, producing the first
self-overlap configuration.

\medskip
\noindent
\textbf{Case 2: Midpoint Alignment.}

In this case, there exists a positive integer
\(n\) such that
\[
\frac{M-p}{2p}=n+\frac{1}{2}.
\]

Substituting \(M=N/2\), we obtain
\[
\frac{N/2-p}{2p}=n+\frac{1}{2}.
\]

Therefore,
\[
\frac{N}{2p}=2(n+1),
\]
which gives
\[
\boxed{N=4p(n+1).}
\]

Equivalently,
\[
\left\{\frac{N-2p}{4p}\right\}
=\frac{1}{2}.
\]

Thus, \(N/2\) lies exactly halfway between
two consecutive positions in the corresponding
odd composite sequence, producing the second
self-overlap configuration.

\medskip
Since the OCE and its corresponding PE sequence
are identical in reverse order, their relative
alignment is determined by their common midpoint.

For the equally spaced sequence considered here,
the two central configurations are midpoint
membership and midpoint alignment.

These two configurations exhaust the possible
self-overlap cases under the stated sequence
construction. Therefore, no third self-overlap
configuration is possible.

Hence, the OCE and its corresponding PE sequence
exhibit self-overlap if and only if one of the
two stated conditions is satisfied.
\end{proof}

\paragraph{Example 1: Self-Overlap through
Midpoint Membership.}

Let \(N=126\), so that
\[
\frac{N}{2}=63.
\]
(See Figure~\ref{fig:self-overlap-belong-to}.)

For \(p=3\),
\[
\frac{63-3}{2(3)}
=\frac{60}{6}
=10,
\]
and
\[
\left\{\frac{63-3}{6}\right\}=0.
\]

For \(p=7\),
\[
\frac{63-7}{2(7)}
=\frac{56}{14}
=4,
\]
and
\[
\left\{\frac{63-7}{14}\right\}=0.
\]

In both cases, the fractional parts are equal
to zero. Therefore, \(N/2\) belongs to the
corresponding odd composite sequences, producing
self-overlap.

\begin{figure}[htbp]
    \centering
    \includegraphics[width=0.85\textwidth]{BelongTo.png}
    \caption{Self-overlap between OCE and its
    corresponding PE sequence when \(N/2\)
    belongs to the odd composite sequence.}
    \label{fig:self-overlap-belong-to}
\end{figure}

\paragraph{Example 2: Self-Overlap through
Midpoint Alignment.}

Let \(N=84\), so that
\[
\frac{N}{2}=42.
\]
(See Figure~\ref{fig:self-overlap-midpoint}.)

For \(p=3\),
\[
\frac{42-3}{2(3)}
=\frac{39}{6}
=6.5,
\]
and
\[
\left\{\frac{42-3}{6}\right\}=0.5.
\]

For \(p=7\),
\[
\frac{42-7}{2(7)}
=\frac{35}{14}
=2.5,
\]
and
\[
\left\{\frac{42-7}{14}\right\}=0.5.
\]

In both cases, the fractional parts are equal
to \(0.5\). Therefore, \(N/2\) lies exactly
halfway between two consecutive positions
in each corresponding odd composite sequence,
producing self-overlap.

\begin{figure}[htbp]
    \centering
    \includegraphics[width=0.85\textwidth]{MidpointOverlap.png}
    \caption{Self-overlap between OCE and its
    corresponding PE sequence when \(N/2\)
    lies halfway between two consecutive positions.}
    \label{fig:self-overlap-midpoint}
\end{figure}

\subsection{Combined Elimination for Individual Prime-Based Sequences}

\begin{figure}[htbp]
    \centering
    \includegraphics[width=\textwidth, keepaspectratio]{SQ1.png}
    \caption{ One sequence Compound elimination}
    \label{fig:sq1}
\end{figure}
\begin{lemma}[Additional Elimination under Self-Overlap]
If the fractional part of
\[
\frac{N/2-p}{2p}
\]
is either \(0\) or \(1/2\), that is,
\[
\left\{\frac{N/2-p}{2p}\right\}
\in\left\{0,\frac12\right\},
\]
then the Odd Composite Elimination (OCE) and
the corresponding Pair Elimination (PE) sequences
are given by
\[
OCE_p=p+2pr_p
\]
and
\[
PE_p=N-p-2pr_p,
\]
respectively.

Under this self-overlap condition, the corresponding
central positions of the two sequences coincide.
However, the starting point of the PE sequence
is shifted by one position relative to the endpoint
of the OCE sequence.

Consequently, the total number of distinct
eliminations produced by the two processes is
\[
CE_p=
\begin{cases}
0,
&
\displaystyle
\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor=0,
\\[10pt]
\displaystyle
1+
\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor,
&
\displaystyle
\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor>0.
\end{cases}
\]

\end{lemma}

\begin{proof}
If \(N-3<3p\), the elimination count of the corresponding \(p\)-base sequence is zero.

By the self-overlap condition, the OCE and its
corresponding PE sequence have the same central
alignment. Since the PE sequence is obtained by
reversing the order of the OCE sequence, their
corresponding central positions coincide.

However, the starting point of the PE sequence
begins at the second position relative to the
endpoint of the OCE sequence. Thus, the two
sequences do not coincide at this endpoint;
instead, a one-position shift occurs.

Because the OCE and PE sequences are identical
in reverse order, a one-position shift at one
endpoint necessarily produces a corresponding
one-position shift at the opposite endpoint.
Therefore, the first element \(p\) is also
eliminated by the PE process.

Hence, all corresponding interior elimination
positions coincide, while the endpoint shifts
contribute exactly one additional distinct
elimination.

Therefore, the total elimination count is
\[
CE_p=
\begin{cases}
0,
&
\displaystyle
\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor=0,
\\[10pt]
\displaystyle
1+
\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor,
&
\displaystyle
\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor>0.
\end{cases}
\]
\[
\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor
+1
=
\frac{N}{2p}
+r_p^U-O_p^U.
\]

\[
r_p^U
=
1
-\frac{3}{2p}
-\frac{p}{2p}
=\frac{1}{2}
-\frac{3}{2p}.
\]
This completes the proof.
\end{proof}
\begin{lemma}[Total Elimination under Non-Self-Overlap]

If
\[
\left\{\frac{N/2-p}{2p}\right\}
\notin
\left\{0,\frac12\right\},
\]
then the Odd Composite Elimination (OCE) and
the corresponding Pair Elimination (PE) occur
without self-overlap.

Since the PE sequence is the reverse counterpart
of the OCE sequence, both processes contain the
same number of elimination positions.

Consequently, the total number of distinct
eliminations is twice the number of eliminations
in the OCE process:
\[
\boxed{CE_p=2OCE_p.}
\]

\end{lemma}

\begin{proof}
By the stated fractional-part condition,
\(N/2\) neither belongs to the corresponding
odd composite sequence nor lies halfway between
two consecutive positions in that sequence.

Therefore, the OCE and its corresponding PE
sequence do not exhibit self-overlap.

Since the PE sequence is obtained by reversing
the order of the OCE sequence, the two processes
contain equal numbers of elimination positions.

Furthermore, under the non-self-overlap condition,
no elimination position is counted by both
corresponding processes.

Hence, the total number of distinct eliminations
is
\[
CE_p=OCE_p+PE_p.
\]

Using the reverse-order correspondence,
\[
PE_p=OCE_p,
\]
we obtain
\[
\boxed{CE_p=2OCE_p.}
\]

This completes the proof.
\end{proof}
So the combined elimination for each individual sequence based on a prime
can be calculated as follows:

\[
2\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor
=
\frac{N}{p}
+r_p^L-O_p^L
\]

\[
r_p^L=-\frac{3}{p}-1
\]
\[
CE_p =
\begin{cases}
\frac{N}{2p}
+r_p^U-O_p^U,
& \begin{aligned}
&\text{if all self -overlap},
\end{aligned}
\\[12pt]
\frac{N}{p}
+r_p^L-O_p^L,
& \begin{aligned}
&\text{if not all self-overlap },
\end{aligned}
\end{cases}
\]
Based on the calculations presented above, the results
for the primes in the interval from \(3\) to \(\sqrt{N}\)
may vary depending on whether the OCE sequence
associated with each prime exhibits self-overlap.

Therefore, an exact calculation requires each
prime-based sequence to be examined separately
to determine whether self-overlap occurs.

However, when deriving the upper and lower bounds,
we must adopt two separate assumptions for the
prime-based sequences generated by all primes in
the interval \(3\leq p\leq\sqrt{N}\):

\begin{enumerate}
    \item For the upper-bound calculation, assume that
    all corresponding OCE sequences exhibit
    self-overlap.
    
    The smallest possible gap between two distinct odd primes is \(2\). If both \(p\) and \(p+2\) are prime, then
\[
3(p+2)-3p=6.
\]
Since the interval from \(N-3\) to \(N\) has length \(3\), at most one prime sequence can fall within this interval under any circumstances. It is also possible that no prime sequence falls within the interval. Therefore, for the upper-bound calculation, the total count should be reduced by exactly \(1\) or not.

    \item For the lower-bound calculation, assume that
    none of the corresponding OCE sequences exhibit
    self-overlap.
\end{enumerate}

These assumptions provide two extreme cases
for estimating the bounds. They are used for
bound calculations and do not imply that all
sequences actually exhibit the same self-overlap
behavior.
Therefore, the total combined elimination for all individual
prime-based sequences can be calculated as follows:

\[
CE_{p(\mathrm{total})}
=
\begin{cases}
\displaystyle
\sum_{\substack{3\leq p\leq\sqrt{N}\\ p\ \mathrm{prime}}}
\left[
\frac{N}{2p}
+r_p^U-O_p^U
\right]-1(or)0,
& \text{if ‌all self overlap},
\\
\cdots\\
\cdots\\
\cdots\\
\displaystyle
\sum_{\substack{3\leq p\leq\sqrt{N}\\ p\ \mathrm{prime}}}
\left[\frac{N}{p}
+r_p^L-O_p^L)\right],
& \text{if not all self overlap}.
\end{cases}
\]

\begin{figure}[htbp]
    \centering
    \includegraphics[width=\textwidth,height=0.45\textheight,keepaspectratio]{SQ2.png}
    \caption{For Two Overlapping Sequences: Combined Elimination}
    \label{fig:sq2}
\end{figure}

\subsection{Adjustment for Cross-Overlap Two Sequences}

When performing the elimination process for
sequences generated by different primes, some
elements may be included in more than one
sequence. Therefore, these overlapping elements
must be accounted for separately to avoid
double-counting and to obtain the correct total
number of distinct eliminations.

Furthermore, the resulting elimination counts
may vary depending on whether each corresponding
odd composite elimination (OCE) sequence exhibits
self-overlap.
\begin{lemma}[Cross-Overlap under Self-Overlap]

If two OCE sequences, each generated by a
different prime, both exhibit self-overlap,
then their corresponding cross-overlapping
elements must be counted only once.

\end{lemma}

\begin{proof}

The OCE and PE sequences are identical in
reverse order. Since both OCE sequences
exhibit self-overlap with their corresponding
PE sequences, the reverse-order symmetry
causes the corresponding cross-overlapping
elements to coincide.

Consequently, these overlapping elements
are represented in both elimination processes.
To avoid double-counting, each such element
must therefore be counted only once.
\[
\left\lfloor
\frac{N-3+p_1p_2}{2p_1p_2}
\right\rfloor
=
\frac{N}{2p_1p_2}
+r_{p_1p_2}^{U}
-O_{p_1p_2}^{U}
\]

\[
r_{p_1p_2}^{U}=\frac{1}{2}-\frac{3}{2p_1p_2}
\]
\[
O_{p_1p_2}^{U}
=
\left\{
\frac{N-3+p_1p_2}{2p_1p_2}
\right\}
\]
\end{proof}
\begin{lemma}[Cross-Overlap under Partial Self-Overlap]

If exactly one of the two OCE sequences
under consideration exhibits self-overlap,
the corresponding cross-overlap must be
counted twice.

\end{lemma}

\begin{proof}

Suppose that exactly one of the two OCE
sequences exhibits self-overlap, while the
other does not.

In this case, the cross-overlap between
the two OCE sequences and the cross-overlap
between their corresponding PE sequences
remain distinct and must be considered
separately.

However, the overlap between an OCE sequence
and the corresponding PE sequence involves
a sequence that is already included in the
elimination process.

Therefore, when exactly one of the two
OCE sequences exhibits self-overlap, the
cross-overlap contributions from the OCE
sequences and those from the PE sequences
must be counted separately.

Consequently, the corresponding cross-overlap
contribution is counted twice.

\end{proof}

\begin{lemma}[Cross-Overlap under Non-Self-Overlap for two sequence]
Under the non-self-overlap condition, the mutual overlap between the corresponding \(OCE\) and \(PE\)sequences associated with two distinct primes can be calculated as follows, depending on their respective
starting points:
\[
CE_{p_1p_2}
=
\frac{2N}{p_1p_2}
+r_{p_1p_2}
-O_{p_1p_2}
\]
\[
r_{p_1p_2}
=3-\frac{3}{p_1p_2}
-\frac{3}{p_2}
-\frac{(1+2r_2)}{p_1}
,1 \leq r_2 \leq p_1
\]
\[
\begin{aligned}
O_{p_1p_2}
={}&
2\left\{
\frac{N-3+p_1p_2}{2p_1p_2}
\right\}
+
2\left\{
\frac{N-3p_1-(1+2r_2)p_2}{2p_1p_2}+1
\right\}.
\end{aligned}
\]
\end{lemma}

\begin{proof}

When two sequences overlap, their relative common differences are identical, although their starting points are different.

The sequences \(OC_{p_1,p_2}\) and \(PE_{p_1,p_2}\) are identical in reverse order, and their common starting point is \(p_1p_2\).

However, the overlap between \(OC_{p_1}\) and \(PE_{p_2}\), and the overlap between \(OC_{p_2}\) and \(PE_{p_1}\), are also identical in reverse order, but their common starting point is \(3p_1+3p_2\).

By the reverse-identity structure of the Goldbach
system, the corresponding overlap counts satisfy
\[
\begin{aligned}
OC_{p_1}\cap OC_{p_2}
&=PE_{p_1}\cap PE_{p_2},
OC_{p_1}\cap PE_{p_2}
&=OC_{p_2}\cap PE_{p_1}.
\end{aligned}
\]
Based on their respective starting points, the overlap counts can be calculated as follows:

\[
\begin{aligned}
OCE_{p_1p_2}
&=PE_{p_1p_2}
&=\left\lfloor
\frac{N-3+p_1p_2}{2p_1p_2}
\right\rfloor,
\end{aligned}
\]
The overlap range of \(OC_{p_1}\cap PE_{p_2}
,OC_{p_2}\cap PE_{p_1}\) is \(N-3-3p_1-3p_2\).
For the overlap calculation involving
\(
OC_{p_1}\cap PE_{p_2}
\quad\text{and}\quad
OC_{p_2}\cap PE_{p_1},
\)
the first starting point is \(3p_2\), under the condition
\(p_1<p_2\).Therefore, the overlap must be checked and calculated
starting from \(3p_2\) to determine whether an overlap
occurs.

Since \(PE_1\) is originally read in descending
order, from larger to smaller values of \(N\),
when it is read in the opposite direction,
from smaller to larger values, it can be
represented by
\[
R
+2p_1r_1,\qquad R=2p_1\left(
\frac{N-p_1}{2p_1}
-
\left\lfloor
\frac{N-p_1}{2p_1}
\right\rfloor
\right).
\]

Let the first common term of
\(
p_2+2p_2r_2
\)
and
\(
R+2p_1r_1
\)
be \(p_2+2p_2r_2\), \(p_2+2p_2r_2\) is used as the
starting point in the overlap calculation.

Consequently, the starting point of \(OC_{p_2}\)
may vary depending on the remainder of
\(OC_{p_1}\). This variation is given by
\[
1\leq r_2\leq p_1.
\]
So the total number of overlap terms,
\(OC_{p_1}\cap PE_{p_2}\) and 
\(OC_{p_2}\cap PE_{p_1},
\)
can be calculated as follows.
\[
\begin{aligned}
OC_{p_1}\cap PE_{p_2}=
OC_{p_2}\cap PE_{p_1}
&=
\left\lfloor
\frac{N-3p_1-(1+2r_2)p_2}{2p_1p_2}+1
\right\rfloor,1 \leq r_2 \leq p_1.
\end{aligned}
\]

Therefore, the total overlap count for \(p_1p_2\) can be calculated as follows:

\[
\begin{aligned}
CE_{p_1p_2}
={}&
2\left\lfloor
\frac{N-3+p_1p_2}{2p_1p_2}
\right\rfloor
+
2\left\lfloor
\frac{N-3p_1-(1+2r_2)p_2}{2p_1p_2}+1
\right\rfloor,1 \leq r_2 \leq p_1.
\end{aligned}
\]
Therefore, the four overlap configurations form two pairs of equal overlap counts can be calculated as follows:
\[
CE_{p_1p_2}
=
\frac{2N}{p_1p_2}
+r_{p_1p_2}
-O_{p_1p_2}
\]
\[
r_{p_1p_2}
=3-\frac{3}{p_1p_2}
-\frac{3}{p_2}
-\frac{(1+2r_2)}{p_1}
,1 \leq r_2 \leq p_1
\]
\[
\begin{aligned}
O_{p_1p_2}
={}&
2\left\{
\frac{N-3+p_1p_2}{2p_1p_2}
\right\}
+
2\left\{
\frac{N-3p_1-(1+2r_2)p_2}{2p_1p_2}+1
\right\}.
\end{aligned}
\]
\end{proof}
Thus, the result follows.
\[
\displaystyle
CE_{p_1p_2}
=-
\begin{cases}
\frac{N}{2p_1p_2}
+r_{p_1p_2}^{U}
-O_{p_1p_2}^{U},
& \text{if all self-overlap},\\
& \qquad \text{see Fig.~\ref{fig:sq2} for } N=90,
\\[10pt]
\frac{2N}{p_1p_2}
+r_{p_1p_2}^L
-O_{p_1p_2}^L,
& \text{if not all self-overlap},\\
& \qquad \text{see Fig.~\ref{fig:sq2} for } N=68.
\end{cases}
\]
\begin{proposition}
   
When calculating the total cross-overlap among
all sequences, as discussed above, the resulting
values may vary depending on whether each
individual sequence exhibits self-overlap.

However, for the purpose of deriving the upper
and lower bounds, we adopt two separate
assumptions:

\begin{enumerate}
    \item For the upper-bound calculation, we
    assume that all corresponding sequences
    exhibit self-overlap.

    \item For the lower-bound calculation, we assume that
none of the corresponding sequences exhibits
self-overlap.
\end{enumerate}

These assumptions allow us to calculate the
respective bounds by considering the two
extreme cases of self-overlap behavior across
all sequences.
Therefore, the total overlap between the two sequences can be
calculated as follows:
\[
\resizebox{\textwidth}{!}{$\displaystyle
CE_{p_1p_2(\mathrm{total})}
=-
\begin{cases}
\displaystyle\sum_{\substack{3\leq p_1<p_2\leq\sqrt{N}\\
p_1,p_2\ \mathrm{prime}}}
\left[\frac{N}{2p_1p_2}
+r_{p_1p_2}^{U}
-O_{p_1p_2}^{U}\right],
& \text{if all self-overlap},
\\
\cdots\\
\cdots\\
\cdots\\
\displaystyle\sum_{\substack{3\leq p_1<p_2\leq\sqrt{N}\\
p_1,p_2\ \mathrm{prime}}}
\left[
\frac{2N}{p_1p_2}
+r_{p_1p_2}^L
-O_{p_1p_2}^L\right],
& \text{if not all self-overlap}
.
\end{cases}
$}
\]
 
\end{proposition}
\subsection{Adjustment for Cross-Overlap Three Sequences}

When calculating and subtracting the cross-overlap contributions for two sequences as established above, some overlaps involving three sequences generated by the corresponding primes are also excluded. Therefore, these triple-sequence overlaps must be recalculated and added back to the total to obtain the correct total number of distinct eliminations.

Furthermore, the resulting elimination counts may vary depending on whether each corresponding odd composite elimination (OCE) sequence exhibits self-overlap.
\begin{lemma}[Cross-Overlap for Three Sequence under Self-Overlap]

If three OCE sequences, each generated by a different prime, both exhibit self-overlap, then their corresponding cross-overlapping elements must be counted only once.

\end{lemma}

\begin{proof}

The OCE and PE sequences are identical in reverse order. Since the three OCE sequences exhibit self-overlap with their corresponding PE sequences, the reverse-order symmetry causes the corresponding cross-overlapping elements to coincide.

Consequently, these overlapping elements are represented in both elimination processes. To avoid double-counting, each such element must therefore be counted only once.
\[
\begin{aligned}
OCE_{p_1p_2p_3}
&=
\left\lfloor
\dfrac{N-3+p_1p_2p_3}
{2p_1p_2p_3}
\right\rfloor
&=
\dfrac{N}{2p_1p_2p_3}
+r_{p_1p_2p_3}^{U}
-O_{p_1p_2p_3}^{U}.
\end{aligned}
\]

\[
r_{p_1p_2p_3}^{U}=\frac{1}{2}-\frac{3}{2p_1p_2p_3}
\]

\[
O_{p_1p_2p_3}^{U}
=
\left\{
\dfrac{N-3+p_1p_2p_3}
{2p_1p_2p_3}
\right\}.
\]
\end{proof}
The cross-overlap results for three sequences under partial self-overlap conditions yield intermediate values that may vary depending on the specific self-overlap configuration. Therefore, these cases are not included in the present calculation.

\begin{lemma}[Cross-Overlap under Non-Self-Overlap for Three Sequences]

Under the non-self-overlap condition, the mutual overlap among
the corresponding \(OCE\) and \(PE\) sequences associated with
three distinct primes can be calculated as follows:

\[
CE_{p_1p_2p_3}
=
\frac{4N}{p_1p_2p_3}
+r_{p_1p_2p_3}^{L}
-O_{p_1p_2p_3}^{L}.
\]

The remainder term is given by

\[
\begin{aligned}
r_{p_1p_2p_3}^{L}
={}&
7-\frac{3}{p_1p_2p_3}
-\frac{3}{p_2p_3}
-\frac{3}{p_1p_3}
-\frac{3}{p_1p_2}
-\frac{(-1+2r_1)}{p_1}
-\frac{(-1+2r_2)}{p_2}
-\frac{(-1+2r_3)}{p_3}.
\end{aligned}
\]
where\(1 \leq r_1 \leq p_1,1 \leq r_2 \leq p_2,1 \leq r_3 \leq p_3\)

The fractional-part term is

\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
O_{p_1p_2p_3}^{L}
={}&2\left\{
\frac{N-3+p_1p_2p_3}
{2p_1p_2p_3}
\right\}
&+2\left\{
\frac{N-3p_3-(-1+2r_3)p_1p_2}
{2p_1p_2p_3}+1
\right\}
&+2\left\{
\frac{N-3p_2-(-1+2r_2)p_1p_3}
{2p_1p_2p_3}+1
\right\}
&+2\left\{
\frac{N-3p_1-(-1+2r_1)p_2p_3}
{2p_1p_2p_3}+1
\right\}.
\end{aligned}
$}
\]

\end{lemma}

\begin{proof}

When three sequences overlap, their relative common
differences are identical, although their starting points
are different.

By the reverse-identity structure of the Goldbach system,
the eight overlap configurations form four pairs of equal
overlap counts:

\[
\begin{aligned}
OC_{p_1}\cap OC_{p_2}\cap OC_{p_3}
&=
PE_{p_1}\cap PE_{p_2}\cap PE_{p_3},
\\[5pt]
OC_{p_1}\cap OC_{p_2}\cap PE_{p_3}
&=
PE_{p_1}\cap PE_{p_2}\cap OC_{p_3},
\\[5pt]
OC_{p_1}\cap PE_{p_2}\cap OC_{p_3}
&=
PE_{p_1}\cap OC_{p_2}\cap PE_{p_3},
\\[5pt]
PE_{p_1}\cap OC_{p_2}\cap OC_{p_3}
&=
OC_{p_1}\cap PE_{p_2}\cap PE_{p_3}.
\end{aligned}
\]

Their respective first starting points are
\(
\begin{aligned}
s_1=p_1p_2p_3,
s_2=p_1p_2,
s_3=p_1p_3,
s_4=p_2p_3.
\end{aligned}
\)

Since the common difference is \(2p_1p_2p_3\),
the corresponding overlap counts are

\[
OCE_{p_1p_2p_3}=PE_{p_1p_2p_3}
=
\left\lfloor
\frac{N-3+p_1p_2p_3}
{2p_1p_2p_3}
\right\rfloor,
\] 
When calculating the overlaps
\(
OCE_{p_1p_2}\cap PE_{p_3}
= OCE_{p_3}\cap PE_{p_1p_2}\),
\(OCE_{p_1p_3}\cap PE_{p_2}
= OCE_{p_2}\cap PE_{p_1p_3}\) and
\(OCE_{p_2p_3}\cap PE_{p_1}
= OCE_{p_1}\cap PE_{p_2p_3},
\)
the presence of reverse-identical sequences causes the
starting points to shift. Consequently, the previous method
no longer gives an exact count of the overlapping terms.

The first common terms of the corresponding sequences must be determined by comparing the remainders recalculated from \(PE_{p_1}\), \(PE_{p_2}\), and \(PE_{p_3}\), respectively, when read in ascending order, together with
\[
R+2p_1r_1,\qquad
R+2p_2r_2,\qquad
R+2p_3r_3.
\]
These first common terms must then be taken as the starting points for the corresponding overlap calculations.

The starting point of the corresponding sequence are
\[
\begin{aligned}
&(-1+2r_3)p_1p_2,1 \leq r_3 \leq p_3,\\
&(-1+2r_2)p_1p_3,1 \leq r_2 \leq p_2,\quad\text{or}\\
&(-1+2r_1)p_2p_3,1 \leq r_1 \leq p_1,
\end{aligned}
\]
So the number of overlapping terms can be calculated as follows.
\[
OCE_{p_1p_2}\cap PE_{p_3}=OCE_{p_3}\cap PE_{p_1p_2}
=
\left\lfloor
\frac{N-3p_3-(-1+2r_3)p_1p_2}
{2p_1p_2p_3}+1
\right\rfloor,\]
\[
OCE_{p_1p_3}\cap PE_{p_2}=OCE_{p_2}\cap PE_{p_1p_3}
=
\left\lfloor
\frac{N-3p_2-(-1+2r_2)p_1p_3}
{2p_1p_2p_3}+1
\right\rfloor,\]
\[
OCE_{p_2p_3}\cap PE_{p_1}=OCE_{p_1}\cap PE_{p_2p_3}
=
\left\lfloor
\frac{N-3p_1-(-1+2r_1)p_2p_3}
{2p_1p_2p_3}+1
\right\rfloor.
\]

Therefore, the total three-sequence overlap count is
\[
CE_{p_1p_2p_3}
=
\frac{4N}{p_1p_2p_3}
+r_{p_1p_2p_3}^{L}
-O_{p_1p_2p_3}^{L}.
\]

The remainder term is given by

\[
\boxed{
\begin{aligned}
r_{p_1p_2p_3}^{L}
={}&
7-\frac{3}{p_1p_2p_3}
-\frac{3}{p_2p_3}
-\frac{3}{p_1p_3}
-\frac{3}{p_1p_2}
&-\frac{(-1+2r_1)}{p_1}
-\frac{(-1+2r_2)}{p_2}
-\frac{(-1+2r_3)}{p_3}.
\end{aligned}
}
\]
where\(1 \leq r_1 \leq p_1,1 \leq r_2 \leq p_2,1 \leq r_3 \leq p_3\)

Using the identity

\[
\lfloor x\rfloor=x-\{x\},
\]
The fractional-part term is

\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
O_{p_1p_2p_3}^{L}
={}&2\left\{
\frac{N-3+p_1p_2p_3}
{2p_1p_2p_3}
\right\}
&+2\left\{
\frac{N-3p_3-(-1+2r_3)p_1p_2}
{2p_1p_2p_3}+1
\right\}
&+2\left\{
\frac{N-3p_2-(-1+2r_2)p_1p_3}
{2p_1p_2p_3}+1
\right\}
&+2\left\{
\frac{N-3p_1-(-1+2r_1)p_2p_3}
{2p_1p_2p_3}+1
\right\}.
\end{aligned}
$}
\]
\end{proof}

Since the overlap among three sequences increases the number of eliminated elements and consequently decreases the number of remaining elements, the upper value \(8OCE_{p_1p_2p_3}+6\) gives the lowest lower bound. Thus, the result follows.
\[
\displaystyle
CE_{p_1p_2p_3}
=
\begin{cases}
\dfrac{N}{2p_1p_2p_3}
+r_{p_1p_2p_3}^{U}
-O_{p_1p_2p_3}^{U},
& \text{if all self-overlap}, \text{see Fig.~\ref{fig:sq2} for } N=90,
\\
\cdots\\
\cdots\\
\cdots\\
\frac{4N}{p_1p_2p_3}
+r_{p_1p_2p_3}^{L}
-O_{p_1p_2p_3}^{L},
& \text{if not all self-overlap},\text{see Fig.~\ref{fig:sq2} for } N=68.
\end{cases}
\]
\begin{proposition}
When calculating the total cross-overlap among
all sequences, as discussed above, the resulting
values may vary depending on whether each
individual sequence exhibits self-overlap.

However, for the purpose of deriving the upper
and lower bounds, we adopt two separate
assumptions:

\begin{enumerate}
    \item For the upper-bound calculation, we
    assume that all corresponding sequences
    exhibit self-overlap.

    \item For the lower-bound calculation, we assume that
none of the corresponding sequences exhibits
self-overlap.
\end{enumerate}

These assumptions allow us to calculate the
respective bounds by considering the two
extreme cases of self-overlap behavior across
all sequences.
Therefore, the total overlap between the three sequences can be
calculated as follows:
\[
\resizebox{\textwidth}{!}{$\displaystyle
CE_{p_1p_2(\mathrm{total})}
=
\begin{cases}
\displaystyle\sum_{\substack{3\leq p_1<p_2<p_3\leq\sqrt{N}\\
p_1,p_2,p_3\ \mathrm{prime}}}
\left[\dfrac{N}{2p_1p_2p_3}
+r_{p_1p_2p_3}^{U}
-O_{p_1p_2p_3}^{U}
\right],
& \text{if all self-overlap},\\
\cdots\\
\cdots\\
\cdots\\
\displaystyle\sum_{\substack{3\leq p_1<p_2<p_3\leq\sqrt{N}\\
p_1,p_2,p_3\ \mathrm{prime}}}
\left[
\frac{4N}{p_1p_2p_3}
+r_{p_1p_2p_3}^{L}
-O_{p_1p_2p_3}^{L}
\right],
& \text{if not all self-overlap}
.
\end{cases}
$}
\]
\end{proposition}

\subsection{Generalization of Cross-Overlap Corrections
for \texorpdfstring{\(k\)}{k} Sequences}

When calculating the total number of distinct
eliminations, the cross-overlap contributions among
different sequences must be taken into account.
As established in the preceding sections, calculating
and subtracting the overlap contributions for fewer
sequences may also exclude certain overlapping elements
involving a larger number of sequences. Therefore,
these higher-order overlaps must be recalculated and
included in the total using the appropriate
inclusion-exclusion signs.

Furthermore, the resulting elimination counts may vary
depending on whether the corresponding odd composite
elimination (OCE) sequences exhibit self-overlap.

\begin{lemma}[Cross-Overlap for \(k\) Sequences
under Self-Overlap]

If \(k\) OCE sequences, each generated by a different
prime, exhibit self-overlap with their corresponding
PE sequences, then their corresponding cross-overlapping
elements coincide under the reverse-order identity.
Consequently, each such overlapping element must be
counted only once.

\end{lemma}

\begin{proof}

The OCE and PE sequences are identical in reverse order.
When the \(k\) OCE sequences exhibit self-overlap with
their corresponding PE sequences, the reverse-order
symmetry causes the corresponding cross-overlapping
elements to coincide.

Consequently, these overlapping elements are represented
in both elimination processes. To avoid double-counting,
each such element must therefore be counted only once.
\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
CE_{p_1\cdots p_k}^{U}
={}&
\left\lfloor
\frac{N-3+\displaystyle\prod_{i=1}^{k}p_i}
{2\displaystyle\prod_{i=1}^{k}p_i}
\right\rfloor
={}&
\frac{N-3+\displaystyle\prod_{i=1}^{k}p_i}
{2\displaystyle\prod_{i=1}^{k}p_i}
&-
\left\{
\frac{N-3+\displaystyle\prod_{i=1}^{k}p_i}
{2\displaystyle\prod_{i=1}^{k}p_i}
\right\}
={}&
\frac{N}
{2\displaystyle\prod_{i=1}^{k}p_i}-\frac{3}
{2\displaystyle\prod_{i=1}^{k}p_i}
+\frac{1}{2}
&-
\left\{
\frac{N-3+\displaystyle\prod_{i=1}^{k}p_i}
{2\displaystyle\prod_{i=1}^{k}p_i}
\right\}.
\end{aligned}
$}
\]

Consequently, defining
\[
r_{p_1\cdots p_k}^{U}=\frac{1}{2}-\frac{3}
{2\displaystyle\prod_{i=1}^{k}p_i}
\]
and
\[
O_{p_1\cdots p_k}^{U}
=
\left\{
\frac{N-3+\displaystyle\prod_{i=1}^{k}p_i}
{2\displaystyle\prod_{i=1}^{k}p_i}
\right\},
\]
the total upper-bound cross-overlap is
\[
\displaystyle
CE_{p_1\cdots p_k(\mathrm{total})}^{U}
=
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt{N}\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
\left[
\frac{N}
{2\displaystyle\prod_{i=1}^{k}p_i}
+r_{p_1\cdots p_k}^{U}
-O_{p_1\cdots p_k}^{U}
\right].
\]
\end{proof}

The cross-overlap results for \(k\) sequences under
partial self-overlap conditions may yield intermediate
values that vary depending on the specific
self-overlap configuration. Therefore, these cases
are not included in the present calculation.

\begin{lemma}[Cross-Overlap under Non-Self-Overlap for \(k\) Sequences]

Let \(p_1,p_2,\ldots,p_k\) be \(k\) distinct primes.

Under the non-self-overlap condition, the mutual overlap
among the corresponding \(OCE\) and \(PE\) sequences
associated with \(k\) distinct primes can be calculated
as follows:

\[
\begin{aligned}
CE_{p_1p_2\cdots p_k}
={}&
\frac{2^{k-1}N}
{\displaystyle\prod_{i=1}^{k}p_i}
&+r_{p_1p_2\cdots p_k}^{L}
-O_{p_1p_2\cdots p_k}^{L}.
\end{aligned}
\]

The remainder term is given by

\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
r_{p_1\cdots p_k}^{L}
={}&
2^k-1-\frac{3}
{\displaystyle\prod_{i=1}^{k}p_i}
&-
\frac{
\displaystyle\sum_{j=1}^{k}
\left(
3p_j+
(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i
\right)
+
\displaystyle\sum_A
\left(
\displaystyle\prod_{i\in A}p_i
+
(-1+2r_A)
\displaystyle\prod_{i\notin A}p_i
\right)
}{
\displaystyle\prod_{i=1}^{k}p_i
}.
\end{aligned}
$}
\]

The fractional-part contribution is

\[
\resizebox{\textwidth}{!}{$\displaystyle
\begin{aligned}
O_{p_1\cdots p_k}^{L}
={}&
2\left\{
\frac{
N-3+\displaystyle\prod_{i=1}^{k}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}
\right\}
&+
2\sum_{j=1}^{k}
\left\{
\frac{
N-3p_j-(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\}
&+
2\sum_A
\left\{
\frac{
N-
\displaystyle\prod_{i\in A}p_i
-(-1+2r_A)
\displaystyle\prod_{i\notin A}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\}.
\end{aligned}
$}
\]

\end{lemma}

\begin{proof}

When \(k\) distinct primes are considered, each prime
generates a corresponding \(OCE\) sequence and \(PE\)
sequence.

Consequently, the total number of possible overlap
configurations is \(2^k\).

By the reverse-identity structure of the Goldbach system,
these configurations form \(2^{k-1}\) pairs of
reverse-identical overlap counts.

The first start point is defined as the largest
product among the two corresponding sequences
whose overlap is being calculated.Since the \(PE\) sequences are involved, the first common term between each corresponding \(OCE\) sequence and the corresponding \(PE\) sequence, which is redefined in the form of its remainder plus common difference, must be determined. This first common term must then be taken as the starting point for the overlap calculation.

For example, consider
\[
OC_{p_1}\cap PE_{p_2\cdots p_k}
\quad\text{or}\quad
OC_{p_2\cdots p_k}\cap PE_{p_1}.
\]

Since
\[
p_1<\prod_{i=2}^{k}p_i,
\]
the first start point is
\[
\prod_{i=2}^{k}p_i.
\]

If
\[
N-3>\prod_{i=2}^{k}p_i,
\]
we proceed to determine whether an overlap
actually occurs.

The shifted starting point is given by
\[
(-1+2r_1)\prod_{i=2}^{k}p_i,
\]
where
\[
1\leq r_1\leq p_1,
\qquad r_1\in\mathbb{Z}.
\]

The value of $r_1$ depends on the corresponding
remainder. Therefore, the first start point
is a preliminary threshold, whereas the shifted
starting point determines the actual first
overlapping term.
The first pair of configurations has the starting point

\[
\resizebox{\textwidth}{!}{%
$\displaystyle
\begin{array}{c|c|c|c}
\text{Overlap Sequence}
& \text{First start point}
& \text{Starting point shift}
& \text{shift Range}
\\ \hline
OCE_{p_1\cdots p_k}=PE_{p_1\cdots p_k}
& \displaystyle\prod_{i=1}^{k}p_i
& - & -
\\[6pt]
\begin{gathered}
OC_{p_1}\cap PE_{p_2\cdots p_k}
=OC_{p_2\cdots p_k}\cap PE_{p_1}
\end{gathered}
& \displaystyle\prod_{i=2}^{k}p_i
& (-1+2r_1)\displaystyle\prod_{i=2}^{k}p_i
& 1\le r_1\le p_1
\\[6pt]
\vdots & \vdots & \vdots & \vdots
\\[6pt]
\begin{gathered}
OC_{p_1p_2}\cap PE_{p_3\cdots p_k}
=OC_{p_3\cdots p_k}\cap PE_{p_1p_2}
\end{gathered}
& \displaystyle\prod_{i=3}^{k}p_i
& (-1+2r_{12})\displaystyle\prod_{i=3}^{k}p_i
& 1\le r_{12}\le p_1p_2
\\[6pt]
\vdots & \vdots & \vdots & \vdots
\\[6pt]
\begin{gathered}
OC_{p_1p_2p_3}\cap PE_{p_4\cdots p_k}
=OC_{p_4\cdots p_k}\cap PE_{p_1p_2p_3}
\end{gathered}
& \displaystyle\prod_{i=4}^{k}p_i
& (-1+2r_{123})\displaystyle\prod_{i=4}^{k}p_i
& 1\le r_{123}\le p_1p_2p_3
\\[6pt]
\vdots & \vdots & \vdots & \vdots
\end{array}
$%
}
\]
So the number of overlapping terms for kth sequence can be calculated as follows.
\[
OCE_{p_1\cdots p_k}=PE_{p_1\cdots p_k}
=
\left\lfloor
\frac{N-3+\prod_{i=1}^{k}p_i}
{2\prod_{i=1}^{k}p_i}
\right\rfloor,\]
\[
OCE_{p_1}\cap PE_{p_2\cdots p_k}=OCE_{p_2\cdots p_k}\cap PE_{p_1}
=
\left\lfloor
\frac{N-3p_1-(-1+2r_1)\prod_{i=2}^{k}p_i}
{2\prod_{i=1}^{k}p_i}+1
\right\rfloor,\]
\[
OCE_{p_1p_2}\cap PE_{p_3\cdots p_k}=OCE_{p_3\cdots p_k}\cap PE_{p_1p_2}
=
\left\lfloor
\frac{N-p_1p_2-(-1+2r_{12})\prod_{i=3}^{k}p_i}
{2\prod_{i=1}^{k}p_i}+1
\right\rfloor,\]
\[
\resizebox{\textwidth}{!}{%
$\displaystyle
OCE_{p_1p_2p_3}\cap PE_{p_4\cdots p_k}
=
OCE_{p_4\cdots p_k}\cap PE_{p_1p_2p_3}
=
\left\lfloor
\frac{
N-p_1p_2p_3-(-1+2r_{123})\displaystyle\prod_{i=4}^{k}p_i
}{2
\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\rfloor
$%
}
\]
Therefore, the elimination up to the
$k$-th sequence can be calculated as follows.
\[
\resizebox{\textwidth}{!}{$\displaystyle
\begin{aligned}
CE_{p_1\cdots p_k}
={}&
2\left\lfloor
\frac{N-3+\displaystyle\prod_{i=1}^{k}p_i}
{2\displaystyle\prod_{i=1}^{k}p_i}
\right\rfloor
&+2\left\lfloor
\frac{
N-3p_1-(-1+2r_1)\displaystyle\prod_{i=2}^{k}p_i
}{2
\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\rfloor+\cdots
&+2
\left\lfloor
\frac{
N-\displaystyle\prod_{i\in I}p_i
-(-1+2r_I)\displaystyle\prod_{i\in I^c}p_i
}{2
\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\rfloor+\cdots.
\end{aligned}
$}
\]

\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
CE_{p_1\cdots p_k}
=2\Bigg[
&
\left\lfloor
\frac{N-3+\displaystyle\prod_{i=1}^{k}p_i}
{2\displaystyle\prod_{i=1}^{k}p_i}
\right\rfloor
&+
\sum_{j=1}^{k}
\left\lfloor
\frac{
N-3p_j-(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i
}{2
\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\rfloor
&+
\sum_{\substack{
A\subsetneq\{1,\ldots,k\}\\
1\in A,\ 2\leq |A|\leq k-2
}}
\left\lfloor
\frac{
N-
\displaystyle\prod_{i\in A}p_i
-(-1+2r_A)
\displaystyle\prod_{i\notin A}p_i
}{2
\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\rfloor
\Bigg].
\end{aligned}
$}
\]

Using the identity

\[
\lfloor x\rfloor=x-\{x\},
\]

we obtain

\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
CE_{p_1\cdots p_k}
={}&
\frac{2^{k-1}N}
{\displaystyle\prod_{i=1}^{k}p_i}
+2^k-1-\frac{3}
{\displaystyle\prod_{i=1}^{k}p_i}
-
\frac{
\displaystyle\sum_{j=1}^{k}
\left(
3p_j+
(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i
\right)
+
\displaystyle\sum_A
\left(
\displaystyle\prod_{i\in A}p_i
+
(-1+2r_A)
\displaystyle\prod_{i\notin A}p_i
\right)
}{
\displaystyle\prod_{i=1}^{k}p_i
}\\
&-
2\left\{
\frac{
N-3-\displaystyle\prod_{i=1}^{k}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}
\right\}
-2\sum_{j=1}^{k}
\left\{
\frac{
N-3p_j-(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}
\right\}
-
2\sum_A
\left\{
\frac{
N-
\displaystyle\prod_{i\in A}p_i
-(-1+2r_A)
\displaystyle\prod_{i\notin A}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}
\right\}.
\end{aligned}
$}
\]

Define

\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
r_{p_1\cdots p_k}^{L}
={}&
2^k-1-\frac{3}
{\displaystyle\prod_{i=1}^{k}p_i}
&-
\frac{
\displaystyle\sum_{j=1}^{k}
\left(
3p_j+
(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i
\right)
+
\displaystyle\sum_A
\left(
\displaystyle\prod_{i\in A}p_i
+
(-1+2r_A)
\displaystyle\prod_{i\notin A}p_i
\right)
}{
\displaystyle\prod_{i=1}^{k}p_i
}.
\end{aligned}
$}
\]

The fractional-part contribution is

\[
\resizebox{\textwidth}{!}{$\displaystyle
\begin{aligned}
O_{p_1\cdots p_k}^{L}
={}&
2\left\{
\frac{
N-3+\displaystyle\prod_{i=1}^{k}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}
\right\}
&+
2\sum_{j=1}^{k}
\left\{
\frac{
N-3p_j-(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\}
&+
2\sum_A
\left\{
\frac{
N-
\displaystyle\prod_{i\in A}p_i
-(-1+2r_A)
\displaystyle\prod_{i\notin A}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\}.
\end{aligned}
$}
\]

Hence,

\[
\boxed{
CE_{p_1\cdots p_k}
=
\frac{2^{k-1}N}
{\displaystyle\prod_{i=1}^{k}p_i}
+
r_{p_1\cdots p_k}^{L}+
O_{p_1\cdots p_k}^{L}
}
\]
\end{proof}
\begin{proposition}
When calculating the total cross-overlap among
all \(k\) sequences, as discussed above, the resulting
values may vary depending on whether each
individual sequence exhibits self-overlap.

However, for the purpose of deriving the upper
and lower bounds, we adopt two separate
assumptions:

\begin{enumerate}
    \item For the upper-bound calculation, we
    assume that all corresponding sequences
    exhibit self-overlap.

    \item For the lower-bound calculation, we assume that
    none of the corresponding sequences exhibits
    self-overlap.
\end{enumerate}

These assumptions allow us to calculate the
respective bounds by considering the two
extreme cases of self-overlap behavior across
all sequences.

Therefore, the total overlap among the \(k\) sequences
can be calculated as follows:
\[
\resizebox{\textwidth}{!}{$\displaystyle
\begin{aligned}
CE_{p_1\cdots p_k(\mathrm{total})}
=
\begin{cases}
\displaystyle
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt{N}\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
\left[
\dfrac{N}
{2\displaystyle\prod_{i=1}^{k}p_i}
+r_{p_1\cdots p_k}^{U}
-O_{p_1\cdots p_k}^{U}
\right],
& \text{if all self-overlap},\\
\cdots\\
\cdots\\
\cdots\\
\displaystyle
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt{N}\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
\left[
\dfrac{2^{k-1}N}
{\displaystyle\prod_{i=1}^{k}p_i}
+r_{p_1\cdots p_k}^{L}
-O_{p_1\cdots p_k}^{L}
\right],
& \text{if not all self-overlap}.
\end{cases}
\end{aligned}
$}
\]
\end{proposition}

\begin{proposition}[Total Compound Elimination]
The total number of Compound Eliminations
\((CE_{\mathrm{total}})\) can be calculated
under two extreme assumptions regarding
self-overlap among all sequences, as follows:
\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
CE_{\mathrm{total}}^U
={}&
\sum_{\substack{3\leq p\leq\sqrt N\\p\ \mathrm{prime}}}
\left[
\frac{N}{2p}
+r_p^U
-O_p^U
\right]-1
&-
\sum_{\substack{
3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}
}}
\left[
\frac{N}{2p_1p_2}
+r_{p_1p_2}^U
-O_{p_1p_2}^U
\right]
&+\cdots+(-1)^{k-1}
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
\left[
\frac{N}{2\displaystyle\prod_{i=1}^{k}p_i}
+r_{p_1\cdots p_k}^U
-O_{p_1\cdots p_k}^U
\right].
\end{aligned}
$}
\]
\[
\boxed{
CE_{\mathrm{total}}^U
=
M_U(N)+R_U-O_{\mathrm{total}}^U
}
\]
\[
\begin{aligned}
M_U(N)
={}&
\sum_{\substack{3\leq p\leq\sqrt N\\p\ \mathrm{prime}}}
\frac{N}{2p}
&-
\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}
\frac{N}{2p_1p_2}
&+\cdots+(-1)^{k-1}
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N
\\p_1,\ldots,p_k\ \mathrm{prime}}}
\frac{N}{2\displaystyle\prod_{i=1}^{k}p_i}.
\end{aligned}
\]
\[
\begin{aligned}
R_U
={}&
\sum_{\substack{3\leq p\leq\sqrt N\\p\ \mathrm{prime}}}
r_p^U -1
&-
\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}
r_{p_1p_2}^U
&+\cdots+(-1)^{k-1}
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N
\\p_1,\ldots,p_k\ \mathrm{prime}}}
r_{p_1\cdots p_k}^U.
\end{aligned}
\]
\[
\begin{aligned}
O_{\mathrm{total}}^U
={}&
\sum_{\substack{3\leq p\leq\sqrt N\\p\ \mathrm{prime}}}
O_p^U
&-
\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}
O_{p_1p_2}^U
&+\cdots+(-1)^{k-1}
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N
\\p_1,\ldots,p_k\ \mathrm{prime}}}
O_{p_1\cdots p_k}^U.
\end{aligned}
\]
\[
r_{p_1\cdots p_k}^{U}=\frac{1}{2}-\frac{3}
{2\displaystyle\prod_{i=1}^{k}p_i}
\]
\[
O_{p_1\cdots p_k}^U
=
-\left\{
\frac{
N-3+\displaystyle\prod_{i=1}^{k}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}
\right\}
\]

\[
\boxed{
\begin{aligned}
R_U
={}&
\frac{1}{2}
\left[
\sum_p 1
-\sum_{p_1<p_2}1
+\cdots
+(-1)^{k-1}
\sum_{p_1<\cdots<p_k}1
\right]
\\
&-
3
\left[
\sum_p \frac{1}{2p}
-\sum_{p_1<p_2}\frac{1}{2p_1p_2}
+\cdots
+(-1)^{k-1}
\sum_{p_1<\cdots<p_k}
\frac{1}{2\displaystyle\prod_{i=1}^{k}p_i}
\right]-1.
\end{aligned}
}
\]
\noindent
By the Inclusion--Exclusion Principle, the alternating
summations can be expressed in product form using
\[
\prod_p(1-a_p)
=
1-\sum_p a_p
+\sum_{p_1<p_2}a_{p_1}a_{p_2}
-\cdots
+(-1)^k\prod_p a_p.
\]

\noindent
For the first summation, taking \(a_p=1\), we obtain
\[
\begin{aligned}
&\sum_p 1
-\sum_{p_1<p_2}1
+\cdots
+(-1)^{k-1}\sum_{p_1<\cdots<p_k}1
\\
&\qquad=
1-\prod_p(1-1).
\end{aligned}
\]

\noindent
For the second summation, taking \(a_p=1/p\), we obtain
\[
\begin{aligned}
&\sum_p\frac{1}{p}
-\sum_{p_1<p_2}\frac{1}{p_1p_2}
+\cdots
+(-1)^{k-1}
\sum_{p_1<\cdots<p_k}
\frac{1}{\displaystyle\prod_{i=1}^{k}p_i}
\\
&\qquad=
1-\prod_p\left(1-\frac{1}{p}\right).
\end{aligned}
\]

\noindent
Therefore,
\[
\begin{aligned}
R_U
={}&
\frac{1}{2}
\left[
1-\prod_p(1-1)
\right]-
\frac{3}{2}
\left[
1-\prod_p\left(1-\frac{1}{p}\right)
\right]-1.
\end{aligned}
\]

\noindent
Since the prime set is nonempty,
\[
\prod_p(1-1)=0.
\]

\noindent
Consequently,
\[
\boxed{
R_U
=
-1
+
\frac{3}{2}
\prod_{\substack{3\leq p\leq\sqrt N\\
p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right)-1=\frac{3}{2}
\prod_{\substack{3\leq p\leq\sqrt N\\
p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right)
}.
\]
\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
CE_{\mathrm{total}}^L
={}&
\sum_{\substack{
3\leq p\leq\sqrt N\\
p\ \mathrm{prime}
}}
\left[
\frac{N}{2p}
+r_p^L
-O_p^L
\right]
&-
\sum_{\substack{
3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}
}}
\left[
\frac{2(N)}{p_1p_2}
+r_{p_1p_2}^L
-O_{p_1p_2}^L
\right]
&+\cdots+(-1)^{k-1}
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
\left[
\frac{2^{k-1}(N)}
{\displaystyle\prod_{i=1}^{k}p_i}
+r_{p_1\cdots p_k}^L
-O_{p_1\cdots p_k}^L
\right].
\end{aligned}
$}
\]

\[
\boxed{
CE_{\mathrm{total}}^L
=
M_L(N)+R_L-O_{\mathrm{total}}^L
}
\]
\[
\begin{aligned}
M_L(N)
={}&
\sum_{\substack{
3\leq p\leq\sqrt N\\
p\ \mathrm{prime}
}}
\frac{N}{2p}
&-
\sum_{\substack{
3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}
}}
\frac{2(N)}{p_1p_2}
&+\cdots+(-1)^{k-1}
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
\frac{2^{k-1}(N)}
{\displaystyle\prod_{i=1}^{k}p_i}.
\end{aligned}
\]
\[
\begin{aligned}
R_L
={}&
\sum_{\substack{
3\leq p\leq\sqrt N\\
p\ \mathrm{prime}
}}
r_p^L
&-
\sum_{\substack{
3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}
}}
r_{p_1p_2}^L
&+\cdots+(-1)^{k-1}
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
r_{p_1\cdots p_k}^L.
\end{aligned}
\]
\[
\begin{aligned}
O_{\mathrm{total}}^L
={}&
\sum_{\substack{
3\leq p\leq\sqrt N\\
p\ \mathrm{prime}
}}
O_p^L
&-
\sum_{\substack{
3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}
}}
O_{p_1p_2}^L
&+\cdots+(-1)^{k-1}
\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
O_{p_1\cdots p_k}^L.
\end{aligned}
\]
\[
\resizebox{\textwidth}{!}{$
\begin{aligned}
r_{p_1\cdots p_k}^{L}
={}&
2^k-1-\frac{3}
{\displaystyle\prod_{i=1}^{k}p_i}
&-
\frac{
\displaystyle\sum_{j=1}^{k}
\left(
3p_j+
(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i
\right)
+
\displaystyle\sum_A
\left(
\displaystyle\prod_{i\in A}p_i
+
(-1+2r_A)
\displaystyle\prod_{i\notin A}p_i
\right)
}{
\displaystyle\prod_{i=1}^{k}p_i
}.
\end{aligned}
$}
\]
\[
\resizebox{\textwidth}{!}{$\displaystyle
\begin{aligned}
O_{p_1\cdots p_k}^{L}
={}&
2\left\{
\frac{
N-3+\displaystyle\prod_{i=1}^{k}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}
\right\}
&+
2\sum_{j=1}^{k}
\left\{
\frac{
N-3p_j-(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\}
&+
2\sum_A
\left\{
\frac{
N-
\displaystyle\prod_{i\in A}p_i
-(-1+2r_A)
\displaystyle\prod_{i\notin A}p_i
}{
2\displaystyle\prod_{i=1}^{k}p_i
}+1
\right\}.
\end{aligned}
$}
\]
\end{proposition}
\section{Goldbach-Pair Counting Framework}

The proposed calculation of Goldbach pairs is based on two successive elimination processes: Odd Composite Elimination and Pair Elimination. These processes operate within the interval
from \(3\) to \(N-3\), where \(N\) is an even integer.

First, odd composite elimination removes all odd composite
numbers within this interval. Consequently, the remaining
numbers consist exclusively of odd primes, which serve as
candidates for forming Goldbach pairs.

Next, pair elimination removes prime candidates whose
complementary numbers are composite. For each remaining
prime \(p\), its complementary number is defined as
\(N-p\). A valid Goldbach pair is therefore a pair of
primes satisfying
\[
p+(N-p)=N.
\]
Thus, both \(p\) and \(N-p\) must be prime for the pair
to satisfy the Goldbach condition.

\section{Central Symmetry of Two Identical Sieves
in Inverse Orientations}
\subsection*{1. Basic Definitions}

\begin{definition}[Odd Integer Interval]
Let \(N\) be an even integer with \(N\geq 6\).
Define the interval of odd integers by
\[
I_N=\{3,5,7,\ldots,N-3\}.
\]
The midpoint of this interval is
\[
M=\frac{N}{2}.
\]
\end{definition}

\begin{definition}[Forward-Oriented Sieve]
Let \(\mathcal{S}_N^{+}\) denote a sieve applied to
\(I_N\) in the forward orientation.

The sieve eliminates odd composite positions
according to the prescribed odd-composite
elimination structure. The surviving positions
form the set
\[
\mathcal{S}_N^{+}=P_N,
\]
where
\[
P_N=\{p\in I_N:p\text{ is prime}\}.
\]
\end{definition}

\begin{definition}[Inverse-Oriented Sieve]
Let \(\mathcal{S}_N^{-}\) denote an identical sieve
structure applied to the same interval \(I_N\),
but in the inverse orientation.

The elimination pattern of this sieve is arranged
in the reverse direction of the forward-oriented
sieve. Its surviving positions are therefore
defined by
\[
\mathcal{S}_N^{-}
=
\{N-p:p\in P_N\}.
\]
\end{definition}

\begin{definition}[Superimposed Sieve]
The superimposed sieve is obtained by placing the
forward-oriented and inverse-oriented sieve
structures over the same interval.

The common surviving positions are defined by
\[
G_N
=
\mathcal{S}_N^{+}\cap\mathcal{S}_N^{-}.
\]
Equivalently,
\[
G_N=P_N\cap\{N-p:p\in P_N\}.
\]
\end{definition}

\subsection*{2. Preliminary Lemmas}

\begin{lemma}[Invariance of the Odd Integer Interval]
For every \(p\in I_N\), the complementary position
\(N-p\) also belongs to \(I_N\).
\end{lemma}

\begin{proof}
Since \(N\) is even and \(p\) is odd,
\(N-p\) is odd.

Furthermore, from
\[
3\leq p\leq N-3,
\]
we obtain
\[
3\leq N-p\leq N-3.
\]
Therefore,
\[
N-p\in I_N.
\]
\end{proof}

\begin{lemma}[Inverse Orientation of the Sieve]
The inverse-oriented sieve is the reflection of
the forward-oriented sieve about the midpoint
\(M=N/2\). Applying the inverse orientation twice
restores the original sieve arrangement.
\end{lemma}

\begin{proof}
Define the reflection mapping
\[
R_N(p)=N-p.
\]
The inverse-oriented sieve is obtained by
reversing the positions of the forward-oriented
sieve. Hence,
\[
\mathcal{S}_N^{-}=R_N(\mathcal{S}_N^{+}).
\]

Applying the same reversal again gives
\[
\begin{aligned}
R_N(R_N(p))
&=N-(N-p)\\
&=p.
\end{aligned}
\]
Thus, the inverse orientation restores the
original orientation.
\end{proof}

\subsection*{3. Main Theorem: Central Symmetry of
Superimposed Sieves}

\begin{theorem}[Central Symmetry of Superimposed Sieves]
Let \(N\geq 6\) be an even integer. Consider two
identical sieve structures applied to the odd
integer interval
\[
I_N=\{3,5,7,\ldots,N-3\},
\]
with one sieve in the forward orientation and
the other in the inverse orientation.

If their surviving sets are
\[
\mathcal{S}_N^{+}=P_N
\quad\text{and}\quad
\mathcal{S}_N^{-}=R_N(P_N),
\]
then their superimposed common surviving set
\[
G_N=\mathcal{S}_N^{+}\cap\mathcal{S}_N^{-}
\]
is centrally symmetric about \(M=N/2\). That is,
\[
p\in G_N
\iff
N-p\in G_N.
\]
\end{theorem}

\begin{proof}
By construction, the two identical sieve
structures are arranged in opposite orientations
over the same interval. Their common surviving
positions are
\[
G_N=P_N\cap R_N(P_N).
\]

Suppose that
\[
p\in G_N.
\]
Then
\[
p\in P_N
\quad\text{and}\quad
p\in R_N(P_N).
\]
The second condition implies that
\[
N-p\in P_N.
\]

Since \(p\in P_N\), the inverse-oriented sieve
also retains the complementary position \(N-p\).
Consequently,
\[
N-p\in R_N(P_N).
\]
Therefore,
\[
N-p\in P_N\cap R_N(P_N)=G_N.
\]

Conversely, applying the same argument to
\(N-p\) gives
\[
N-p\in G_N
\implies p\in G_N.
\]

Hence,
\[
p\in G_N
\iff
N-p\in G_N.
\]

Therefore, the common surviving positions of
the two superimposed, inverse-oriented sieves
are symmetric about the midpoint
\[
M=\frac{N}{2}.
\]
\end{proof}

\subsection*{4. Correspondence with Goldbach Pairs}

\begin{corollary}[Goldbach Pair Correspondence]
Every common surviving position \(p\in G_N\)
determines a Goldbach pair
\[
(p,N-p),
\]
where both components are odd primes and
\[
p+(N-p)=N.
\]
\end{corollary}

\begin{proof}
Since
\[
p\in G_N
=
P_N\cap R_N(P_N),
\]
both \(p\) and \(N-p\) belong to \(P_N\).
Thus, both numbers are odd primes.

Furthermore,
\[
p+(N-p)=N.
\]
Therefore, \((p,N-p)\) is a Goldbach pair.
\end{proof}

\begin{corollary}[Goldbach Pair Existence Criterion]
The even integer \(N\) has a Goldbach pair
whose two prime components belong to \(I_N\)
if and only if
\[
G_N\neq\varnothing.
\]
\end{corollary}

\begin{proof}
If \(G_N\neq\varnothing\), there exists
\(p\in G_N\). By the preceding corollary,
\((p,N-p)\) is a Goldbach pair.

Conversely, suppose that \(N\) has a Goldbach
pair \((p,q)\), where \(p,q\in P_N\).
Since
\[
p+q=N,
\]
we have
\[
q=N-p.
\]
Thus, \(p\) survives both the forward-oriented
and inverse-oriented sieves. Hence,
\[
p\in G_N.
\]
Therefore,
\[
G_N\neq\varnothing.
\]
\end{proof}

\subsection*{5. Application to the Two-Sieve
Elimination Process}

The two identical sieve structures can be
interpreted through the following complementary
elimination processes:

\begin{enumerate}
    \item The forward-oriented sieve applies
    Odd Composite Elimination (OCE), removing
    odd composite positions from the interval.

    \item The inverse-oriented sieve applies the
    corresponding elimination structure in the
    reverse direction, representing the
    complementary Pair Elimination (PE) process.

    \item Both sieve structures are superimposed
    over the same odd integer interval, with
    their orientations reversed relative to
    one another.

    \item Positions eliminated by either sieve
    are excluded from the common surviving set.

    \item Positions surviving both sieve
    structures constitute \(G_N\), representing
    the complementary prime positions that
    form Goldbach pairs.

\end{enumerate}

The central symmetry arises from the inverse
orientation of the two identical sieve
structures. Each common surviving position
has a corresponding complementary position
on the opposite side of the midpoint.

This establishes the structural symmetry of
the superimposed sieve system. However, the
symmetry alone does not establish that
\(G_N\) is nonempty for every even integer
\(N\geq 6\).

\begin{figure}[htbp]
\centering
\IfFileExists{Fig2.png}{
    \includegraphics[
        width=1\textwidth,
        height=0.3\textheight,
        keepaspectratio
    ]{Fig2.png}
}{
    \fbox{
        \parbox{0.75\textwidth}{
            \centering Figure 2 image file (Fig2.png) not provided.
        }
    }
}
\end{figure}

In this elimination process, the pair (1, N-1) is excluded; although 1 +(N-1) = N, the number 1 is not a prime number.

\begin{lemma}[Proposed Goldbach-pair counting expression]

The following expression is proposed for the number of Goldbach
pairs after the combined elimination process:

\[
N_{GB}
=
\left\lceil
\frac{\frac{N}{2}-CE_{\mathrm{total}}}{2}
\right\rceil-1
\]
\end{lemma}
\subsection{Derivation of the Proposed Upper and Lower Estimates}

The upper and lower bounds are derived by substituting the
two corresponding expressions for \(CE_{\mathrm{total}}\).

\begin{lemma}[Proposed Upper Bound under Complete Overlap]
If all odd composite sequences generated by the primes in
the interval from \(3\) to \(\sqrt{N}\) completely overlap
with their corresponding pair elimination sequences, then
the minimum possible number of eliminations occurs.
Consequently, the number of Goldbach pairs calculated
under this assumption provides an upper bound.
\[
N_{GB}^U
=
\left\lceil
\frac{\frac{N}{2}-CE_{\mathrm{total}}^U}{2}
\right\rceil-1
\]
\end{lemma}
\subsubsection{3. Asymptotic Form of the Upper Bound}

\[
CE_{\mathrm{total}}^U
=
M_U(N)+R_U-O_{\mathrm{total}}^U
\]
\[
\begin{aligned}
M_U(N)
={}&
\sum_{\substack{3\leq p\leq\sqrt N\\p\ \mathrm{prime}}}
\frac{N}{2p}
&-
\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}
\frac{N}{2p_1p_2}
&+\cdots+
(-1)^{k-1}\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}}}
\frac{N}{2\displaystyle\prod_{i=1}^{k}p_i}.
\end{aligned}
\]
\[
\boxed{
R_U
=\frac{3}{2}
\prod_{\substack{3\leq p\leq\sqrt N\\
p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right)
}.
\]
\[
\begin{aligned}
O_{\mathrm{total}}^U
={}&
\sum_{\substack{3\leq p\leq\sqrt N\\p\ \mathrm{prime}}}
O_p^U
&-
\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}
O_{p_1p_2}^U
&+\cdots+
(-1)^{k-1}\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}}}
O_{p_1\cdots p_k}^U.
\end{aligned}
\]

Using the inclusion-exclusion identity,

\[
\begin{aligned}
&
\sum_p\frac{1}{p}
-\sum_{p_1<p_2}\frac{1}{p_1p_2}
+\cdots
&\quad+
(-1)^{k-1}
\sum_{p_1<\cdots<p_k}
\frac{1}{\prod_{i=1}^{k}p_i}
&=
1-
\prod_{\substack{3\leq p\leq\sqrt{N}\\
p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right),
\end{aligned}
\]

we obtain

\[
\begin{aligned}
CE_{\mathrm{total}}^{(U)}
\approx{}&
\frac{N}{2}
\left[
1-
\prod_{\substack{3\leq p\leq\sqrt{N}
p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right)
\right]
&+R_U-O_{\mathrm{total}}^U.
\end{aligned}
\]

Substituting above Equation  into \(N_{GB}^U\) Equation , we obtain

\[
\resizebox{\textwidth}{!}{$
\displaystyle
\begin{aligned}
N_{GB}^{(U)}
\approx{}&
\frac{1}{2}
\left\{
\frac{N}{2}
-
\frac{N}{2}
\left[
1-
\prod_{\substack{3\leq p\leq\sqrt{N}\\
p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right)
\right]
-R_U(N)+O_{\mathrm{total}}^U
\right\}-1
={}&
\frac{N}{4}
\prod_{\substack{3\leq p\leq\sqrt{N}\\
p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right)
-1
-\frac{R_U(N)-O_{\mathrm{total}}^U}{2}.
\end{aligned}
$}
\]

Therefore, the asymptotic upper-bound expression
including the remainder term is

\[
\boxed{
N_{GB}^{(U)}
\approx
\frac{N}{4}
\prod_{\substack{3\leq p\leq\sqrt{N}
p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right)
-1-\frac{R_U(N)-O_{\mathrm{total}}^U}{2}.
}
\]

\begin{lemma}[Proposed Lower Bound under Complete Non-Overlap]
If none of the odd composite sequences generated by the
primes in the interval from \(3\) to \(\sqrt{N}\) overlap
with their corresponding pair elimination sequences, then
the maximum possible number of eliminations occurs.
Consequently, the number of Goldbach pairs calculated
under this assumption provides a lower bound.
\[
N_{GB}^L
=
\left\lceil
\frac{\frac{N}{2}-CE_{\mathrm{total}}^L}{2}
\right\rceil-1
\]
\end{lemma}

\subsubsection{4. Asymptotic Form of the Lower Bound}

\[
CE_{\mathrm{total}}^L
=
M_L(N)+R_L-O_{\mathrm{total}}^L
\]
\[
\begin{aligned}
M_L(N)
={}&
\sum_{\substack{
3\leq p\leq\sqrt N\\
p\ \mathrm{prime}
}}
\frac{N}{2p}
&-
\sum_{\substack{
3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}
}}
\frac{2(N)}{p_1p_2}
&+\cdots+
(-1)^{k-1}\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
\frac{2^{k-1}(N)}
{\displaystyle\prod_{i=1}^{k}p_i}.
\end{aligned}
\]
\[
\begin{aligned}
R_L
={}&
\sum_{\substack{
3\leq p\leq\sqrt N\\
p\ \mathrm{prime}
}}
r_p^L
&-
\sum_{\substack{
3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}
}}
r_{p_1p_2}^L
&+\cdots+
(-1)^{k-1}\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
r_{p_1\cdots p_k}^L.
\end{aligned}
\]
\[
\begin{aligned}
O_{\mathrm{total}}^L
={}&
\sum_{\substack{
3\leq p\leq\sqrt N\\
p\ \mathrm{prime}
}}
O_p^L
&-
\sum_{\substack{
3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}
}}
O_{p_1p_2}^L
&+\cdots+
(-1)^{k-1}\sum_{\substack{
3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}
}}
O_{p_1\cdots p_k}^L.
\end{aligned}
\]
where the constant remainder term is
\[
\resizebox{\textwidth}{!}{$
\displaystyle
\begin{aligned}
R_L
={}&
\sum_{\substack{3\leq p\leq\sqrt N\\
p\ \mathrm{prime}}}
\left(-\frac{3}{p}-1\right)
-
\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}
\left(
3-\frac{3}{p_1p_2}-\frac{3}{p_2}
-\frac{1+2r_2}{p_1}
\right)
\\
&+
\sum_{\substack{3\leq p_1<p_2<p_3\leq\sqrt N\\
p_1,p_2,p_3\ \mathrm{prime}}}
\left(
7
-\frac{3}{p_1p_2p_3}-\frac{3}{p_2p_3}
-\frac{3}{p_1p_3}
-\frac{3}{p_1p_2}
-\frac{-1+2r_1}{p_1}
-\frac{-1+2r_2}{p_2}
-\frac{-1+2r_3}{p_3}
\right)
-\cdots
\\
&+
(-1)^{k-1}
\sum_{\substack{3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}}}
\left(
2^k-1-\frac{3}
{\displaystyle\prod_{i=1}^{k}p_i}
-\frac{
\displaystyle
\sum_{j=1}^{k}
\left(
3p_j+
(-1+2r_j)
\prod_{\substack{i=1\\i\ne j}}^{k}p_i
\right)
+
\displaystyle
\sum_A
\left(
\prod_{i\in A}p_i
+
(-1+2r_A)
\prod_{i\notin A}p_i
\right)
}{
\displaystyle\prod_{i=1}^{k}p_i
}
\right).
\end{aligned}
$}
\]
\[
\resizebox{\textwidth}{!}{$
\displaystyle
\begin{aligned}
R_L
={}&
-\sum_{\substack{3\leq p\leq\sqrt N\\
p\ \mathrm{prime}}}1
-3\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}1
+7\sum_{\substack{3\leq p_1<p_2<p_3\leq\sqrt N\\
p_1,p_2,p_3\ \mathrm{prime}}}1
-\cdots +
(-1)^{k-1}(2^k-1)
\sum_{\substack{3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}}}1
\\[6pt]
&-3\sum_{\substack{3\leq p\leq\sqrt N\\
p\ \mathrm{prime}}}\frac{1}{p}
+3\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}\frac{1}{p_1p_2}
-3\sum_{\substack{3\leq p_1<p_2<p_3\leq\sqrt N\\
p_1,p_2,p_3\ \mathrm{prime}}}\frac{1}{p_1p_2p_3}
+\cdots
+(-1)^k3
\sum_{\substack{3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}}}
\frac{1}{\displaystyle\prod_{i=1}^{k}p_i}
\\[6pt]
&+
3\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}\frac{1}{p_2}
-
\sum_{\substack{3\leq p_1<p_2<p_3\leq\sqrt N\\
p_1,p_2,p_3\ \mathrm{prime}}}
\left(
\frac{3}{p_2p_3}
+\frac{3}{p_1p_3}
+\frac{3}{p_1p_2}
+\frac{-1+2r_1}{p_1}
+\frac{-1+2r_2}{p_2}
+\frac{-1+2r_3}{p_3}
\right)
-\cdots
\\
&+
(-1)^k
\sum_{\substack{3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}}}
\left[
\sum_{j=1}^{k}
\left(
\frac{3}{\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i}
+\frac{-1+2r_j}{p_j}
\right)
+
\sum_A
\left(
\frac{1}{\displaystyle\prod_{i\notin A}p_i}
+\frac{-1+2r_A}{\displaystyle\prod_{i\in A}p_i}
\right)
\right].
\end{aligned}
$}
\]
\[
\boxed{
\begin{aligned}
R_L
={}&
(-1)^{k+1}-2k-3
+3\prod_{\substack{3\leq p\leq\sqrt N\\
p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right)
\\
&+
3\sum_{\substack{3\leq p_1<p_2\leq\sqrt N\\
p_1,p_2\ \mathrm{prime}}}
\frac{1}{p_2}
\\
&-
\sum_{\substack{3\leq p_1<p_2<p_3\leq\sqrt N\\
p_1,p_2,p_3\ \mathrm{prime}}}
\left(
\frac{3}{p_2p_3}
+\frac{3}{p_1p_3}
+\frac{3}{p_1p_2}
+\frac{-1+2r_1}{p_1}
+\frac{-1+2r_2}{p_2}
+\frac{-1+2r_3}{p_3}
\right)
-\cdots
\\
&+
(-1)^k
\sum_{\substack{3\leq p_1<\cdots<p_k\leq\sqrt N\\
p_1,\ldots,p_k\ \mathrm{prime}}}
\left[
\sum_{j=1}^{k}
\left(
\frac{3}{\displaystyle\prod_{\substack{i=1\\i\ne j}}^{k}p_i}
+\frac{-1+2r_j}{p_j}
\right)
+
\sum_A
\left(
\frac{1}{\displaystyle\prod_{i\notin A}p_i}
+\frac{-1+2r_A}{\displaystyle\prod_{i\in A}p_i}
\right)
\right].
\end{aligned}
}
\]
Using the inclusion-exclusion identity,

\[
\begin{aligned}
&
2\sum_p\frac{1}{p}
-4\sum_{p_1<p_2}\frac{1}{p_1p_2}
+\cdots
&\quad+
(-1)^{k-1}2^k
\sum_{p_1<\cdots<p_k}
\frac{1}{\prod_{i=1}^{k}p_i}
&=
1-
\prod_{\substack{3\leq p\leq\sqrt{N}
p\ \mathrm{prime}}}
\left(1-\frac{2}{p}\right),
\end{aligned}
\]

we obtain

\[
\boxed{
\begin{aligned}
CE_{\mathrm{total}}^{(L)}
\approx{}&
\frac{N}{2}
\left[
1-
\prod_{\substack{3\leq p\leq\sqrt{N}
p\ \mathrm{prime}}}
\left(1-\frac{2}{p}\right)
\right]
&+R_L-O_{\mathrm{total}}^L.
\end{aligned}
}
\]
Substituting above Equation  into \(N_{GB}\) Equation , we obtain
\[
\resizebox{\textwidth}{!}{$
\displaystyle
\begin{aligned}
N_{GB}^{(L)}
\approx{}&
\frac{1}{2}
\left\{
\frac{N}{2}
-
\frac{N}{2}
\left[
1-
\prod_{\substack{3\leq p\leq\sqrt{N}\\ p\ \mathrm{prime}}}
\left(1-\frac{2}{p}\right)
\right]-R_L+O_{\mathrm{total}}^L
\right\}-1
={}&
\frac{N}{4}
\prod_{\substack{3\leq p\leq\sqrt{N}\\ p\ \mathrm{prime}}}
\left(1-\frac{2}{p}\right)-1
-\frac{R_L-O_{\mathrm{total}}^L}{2}.
\end{aligned}
$}
\]

Therefore, the asymptotic lower-bound expression
including the remainder term is

\[
\boxed{
N_{GB}^{(L)}
\approx
\frac{N}{4}
\prod_{\substack{3\leq p\leq\sqrt{N}
p\ \mathrm{prime}}}
\left(1-\frac{2}{p}\right)
-1-\frac{R_L-O_{\mathrm{total}}^L}{2}.
}
\]

\subsubsection{5. Summary of the Asymptotic Expressions}

Combining the leading terms and their corresponding
constant remainder terms, we obtain
\[
\resizebox{\textwidth}{!}{$
\displaystyle
\frac{N}{4}
\prod_{\substack{3\leq p\leq\sqrt{N}\\p\ \mathrm{prime}}}
\left(1-\frac{2}{p}\right)
-1
-\frac{R_L-O_{\mathrm{total}}^L}{2}
\lesssim N_{GB}\lesssim
\frac{N}{4}
\prod_{\substack{3\leq p\leq\sqrt{N}\\p\ \mathrm{prime}}}
\left(1-\frac{1}{p}\right)
-1
-\frac{R_U-O_{\mathrm{total}}^U}{2}
$}
\]
The product terms represent the leading contributions,
whereas \(R_L-O_{\mathrm{total}}^L\) and \(R_U-O_{\mathrm{total}}^U\) represent the
accumulated constant terms arising from the separation
of the leading terms in the floor-function expressions.

The remainder terms are retained in the asymptotic
expressions. Their contributions must be further
examined before the resulting expressions can be
established as rigorous upper and lower bounds.
\section{Practical Calculations}

For example, when \(N=10\),

the upper bound can
be calculated as follows.

Since
\[
\sqrt{10}\approx 3.16,
\]
the only prime number satisfying
\(3\leq p\leq\sqrt{N}\) is \(p=3\).

The upper-bound elimination formula is
\[
CE_{p(\mathrm{total})}
=
\sum_{\substack{3\leq p\leq\sqrt{N}\\
p\ \mathrm{prime}}}
\left[
\frac{N}{2p}+r_p^U-O_p^U
\right]+\varepsilon,
\]
where
\[
\varepsilon\in\{0,1\}.
\]

For \(N=10\) and \(p=3\),
\[
\left\lfloor
\frac{10-3-3}{2(3)}
\right\rfloor
=
\left\lfloor\frac{4}{6}\right\rfloor
=0.
\]

Therefore, \(\varepsilon_3=0\).

The remainder term is
\[
\begin{aligned}
r_3^U
&=
\varepsilon_3-\frac{1}{2}
-\frac{3}{2(3)}\\
&=
0-\frac{1}{2}-\frac{1}{2}\\
&=-1.
\end{aligned}
\]

The fractional-part term is
\[
\begin{aligned}
O_3^U
&=
\left\{
\frac{N-3-p}{2p}
\right\}\\
&=
\left\{
\frac{10-3-3}{2(3)}
\right\}\\
&=\left\{\frac{4}{6}\right\}\\
&=\frac{2}{3}.
\end{aligned}
\]

Consequently,
\[
\begin{aligned}
CE_{p(\mathrm{total})}
&=
\frac{10}{2(3)}+r_3^U-O_3^U\\
&=
\frac{5}{3}-1-\frac{2}{3}\\
&=0.
\end{aligned}
\]

Since the \(p\)-base sequence contributes no
eliminated terms, no additional subtraction
is required.

Finally, substituting this value into the
upper-bound formula,
\[
N_{GB}^U
=
\left\lceil
\frac{\frac{N}{2}-CE_{p(\mathrm{total})}}{2}
\right\rceil-1,
\]
we obtain
\[
\begin{aligned}
N_{GB}^U
&=
\left\lceil
\frac{\frac{10}{2}-0}{2}
\right\rceil-1\\
&=
\left\lceil\frac{5}{2}\right\rceil-1\\
&=3-1\\
&=\boxed{2}.
\end{aligned}
\]

For example, when \(N=44\),

the lower bound can
be calculated as follows.

Since \(\sqrt{44}<7\), the relevant primes are
\(p=3\) and \(p=5\).

The total number of eliminated terms for \(p=3\) is
\[
\begin{aligned}
2\left\lfloor
\frac{44-3-3}{6}
\right\rfloor
&=
2\left\lfloor\frac{38}{6}\right\rfloor\\
&=2(6)\\
&=12.
\end{aligned}
\]

For \(p=5\), the total number of eliminated terms is
\[
\begin{aligned}
2\left\lfloor
\frac{44-3-5}{10}
\right\rfloor
&=
2\left\lfloor\frac{36}{10}\right\rfloor\\
&=2(3)\\
&=6.
\end{aligned}
\]

Since there is no self-overlap, the total number
of eliminations contributed by the individual
sequences is
\[
12+6=18.
\]

Next, consider the common terms between the
sequences corresponding to \(p_1=3\) and \(p_2=5\).

The starting-point shift is determined by
\[
\begin{aligned}
R
&=(N-3p_1)\bmod(2p_1)\\
&=(44-3\times3)\bmod6\\
&=35\bmod6\\
&=35-6\left\lfloor\frac{35}{6}\right\rfloor\\
&=35-6\times5\\
&=5.
\end{aligned}
\]

The corresponding sequences are
\[
5+2p_1r_1=5+6r_1
\]
and
\[
p_2+2p_2r_2=5+10r_2.
\]

Their first common term is \(35\). Therefore,
\[
5+6(5)=35
\]
and
\[
5+10(3)=35.
\]

Thus, \(r_1=3\).

Substituting these values into the pairwise
overlap formula gives
\[
\begin{aligned}
&2\left\lfloor
\frac{44-3+3\cdot5}{2\cdot3\cdot5}
\right\rfloor\\
&\quad+
2\left\lfloor
\frac{44-3\cdot3-(1+2\cdot3)\cdot5}
{2\cdot3\cdot5}+1
\right\rfloor\\
&=
2\left\lfloor\frac{56}{30}\right\rfloor
+
2\left\lfloor\frac{0}{30}+1\right\rfloor\\
&=2(1)+2(1)\\
&=\boxed{4}.
\end{aligned}
\]

Since \(N=44\) has only two relevant primes,
there are no three-sequence overlaps.

Therefore, the total number of eliminated terms is
\[
\boxed{
\begin{aligned}
CE_{\mathrm{total}}
&=18-4\\
&=14.
\end{aligned}}
\]

Finally, substituting this value into the lower-bound
formula
\[
\boxed{
\begin{aligned}
N_{\mathrm{GB}}
&=
\left\lceil
\frac{(N)/2-CE_{\mathrm{total}}}{2}
\right\rceil-1\\
&=
\left\lceil
\frac{(44)/2-14}{2}
\right\rceil-1\\
&=
\left\lceil
\frac{22-14}{2}
\right\rceil-1\\
&=
\left\lceil\frac{8}{2}\right\rceil-1\\
&=\boxed{3}.
\end{aligned}}
\]

The actual Goldbach representations of \(44\) are
\[
\begin{aligned}
44&=3+41,\\
44&=7+37,\\
44&=13+31.
\end{aligned}
\]

Hence, the actual number of Goldbach pairs is
\[
G(44)=3.
\]
For example, when \(N=68\),

the lower bound can
be calculated as follows.
\[
2\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor
\]
For \(p=3\), the total number of eliminated terms is
\[
2\left\lfloor\frac{68-3-3}{6}\right\rfloor
=
2\left\lfloor\frac{62}{6}\right\rfloor
=20.
\]

For \(p=5\), the total number of eliminated terms is
\[
2\left\lfloor\frac{68-3-5}{10}\right\rfloor
=
2\left\lfloor\frac{60}{10}\right\rfloor
=12.
\]

For \(p=7\), the total number of eliminated terms is
\[
2\left\lfloor\frac{68-3-7}{14}\right\rfloor
=
2\left\lfloor\frac{58}{14}\right\rfloor
=8.
\]

Since there is no self-overlap, the total number
of eliminations contributed by the individual
sequences is therefore
\[
20+12+8=40.
\]

Next, the numbers of common terms between pairs
of sequences are calculated as follows.
\[
\begin{aligned}
2\left\lfloor
\frac{N-3+p_1p_2}{2p_1p_2}
\right\rfloor
+
2\left\lfloor
\frac{N-3-3p_1-(1+2r_1)p_2}{2p_1p_2}+1
\right\rfloor,1 \leq r_1 \leq p_1.
\end{aligned}
\]
For \(p_1=3\) and \(p_2=5\),Since the sequences are counted twice, their corresponding first start points and shifted starting points must be determined.

For \(N=68\) and \(p_2=5\), since
\[
3p_2=15<68,
\]
the overlap calculation must be carried out.

The starting-point shift is determined by
\[
\begin{aligned}
R
&= (N-3p_1)\bmod (2p_1)\\
&= (68-3\times 3)\bmod 6\\
&= 59\bmod 6\\
&= 59-6\left\lfloor 59/6\right\rfloor\\
&= 59-6\times 9\\
&= 5.
\end{aligned}
\]

The corresponding sequences are
\[
5+2p_1r_1=5+6r_1
\]
and
\[
p_2+2p_2r_2=5+10r_2.
\]

Their first common term is \(35\). Therefore,
\[
5+6( 5 )=35
\]
and
\[
5+10( 3 )=35.
\]

Therefore, \(r_1=3\)..

\[
\resizebox{\textwidth}{!}{$
\displaystyle
\begin{aligned}
&2\left\lfloor
\frac{68-3+3\cdot5}{2\cdot3\cdot5}
\right\rfloor
+
2\left\lfloor
\frac{68-3\cdot3-(1+2\cdot3)\cdot5}
{2\cdot3\cdot5}+1
\right\rfloor
&=
2\left\lfloor\frac{80}{30}\right\rfloor
+
2\left\lfloor\frac{24}{30}+1\right\rfloor
&=2(2)+2(1)
&=6.
\end{aligned}
$}
\]

For \(p_1=3\) and \(p_2=7\), since the sequences are counted twice, their corresponding first start points and shifted starting points must be determined.

For \(N=68\) and \(p_2=7\), since
\[
3p_2=21<68,
\]
the overlap calculation must be carried out.

The starting-point shift is determined by
\[
\begin{aligned}
R
&= (N-3p_1)\bmod (2p_1)\\
&= (68-3\times 3)\bmod 6\\
&= 59\bmod 6\\
&= 59-6\left\lfloor 59/6\right\rfloor\\
&= 59-6\times 9\\
&= 5.
\end{aligned}
\]

The corresponding sequences are
\[
5+2p_1r_1=5+6r_1
\]
and
\[
p_2+2p_2r_2=7+14r_2.
\]

Their first common term is \(35\). Therefore,
\[
5+6( 5 )=35
\]
and
\[
7+14( 2 )=35.
\]

Therefore, \(r_1=2\).
\[
\resizebox{\textwidth}{!}{$
\displaystyle
\begin{aligned}
&2\left\lfloor
\frac{68-3+3\cdot7}{2\cdot3\cdot7}
\right\rfloor
+
2\left\lfloor
\frac{68-3\cdot3-(1+2\cdot2)\cdot7}
{2\cdot3\cdot7}+1
\right\rfloor
&=
2\left\lfloor\frac{86}{42}\right\rfloor
+
2\left\lfloor\frac{24}{42}+1\right\rfloor
&=2(2)+2(1)
&=6.
\end{aligned}
$}
\]
For \(p_1=5\) and \(p_2=7\),since the sequences are counted twice, their corresponding first start points and shifted starting points must be determined.

For \(N=68\) and \(p_2=7\), since
\[
3p_2=21<68,
\]
the overlap calculation must be carried out.

The starting-point shift is determined by
\[
\begin{aligned}
R
&= (N-3p_1)\bmod (2p_1)\\
&= (68-3\times 5)\bmod 10\\
&= 53\bmod 10\\
&= 53-10\left\lfloor 53/10\right\rfloor\\
&= 53-10\times 5\\
&= 3.
\end{aligned}
\]

The corresponding sequences are
\[
3+2p_1r_1=3+10r_1
\]
and
\[
p_2+2p_2r_2=7+14r_2.
\]

Their first common term is \(63\). Therefore,
\[
3+10(6)=63
\]
and
\[
7+14(4)=63.
\]

Therefore, \(r_1=4\).
\[
\resizebox{\textwidth}{!}{$
\displaystyle
\begin{aligned}
&2\left\lfloor
\frac{68-3+5\cdot7}{2\cdot5\cdot7}
\right\rfloor
+
2\left\lfloor
\frac{68-3\cdot5-(1+2\cdot4)\cdot7}
{2\cdot5\cdot7}+1
\right\rfloor
&=
2\left\lfloor\frac{100}{70}\right\rfloor
+
2\left\lfloor\frac{-10}{70}+1\right\rfloor
&=2(1)+2(0)
&=2.
\end{aligned}
$}
\]
Therefore, the total number of common terms
counted between pairs of sequences is
\[
6+6+2=14.
\]
However, although \(68<3\cdot7\cdot5=105\), 
reverse-identical cross-overlaps still occur in the 
Goldbach calculation. Therefore, three-sequence 
overlaps must also be taken into account.
\[
2\left\lfloor
\frac{N-3+3\cdot5\cdot7}
{2\cdot3\cdot5\cdot7}
\right\rfloor=0
\]

The first common term of \(5+2p_1r_1=5+6r_1\) and \( -p_2p_3+2p_2p_3r=-35+70r\) is \(35\). Therefore,
\[
5+6(5)=35
\]
and
\[
-35+70(1)=35.
\]

Therefore, \(r_1=1\).
\[
2\left\lfloor
\frac{68-3\cdot3-(-1+2(1))5\cdot7}{2\cdot3\cdot5\cdot7}+1
\right\rfloor
=
2\left\lfloor\frac{24}{210}+1\right\rfloor
=2.
\]
The first common term of \(3+2p_2r_2=3+10r_2\) and \( -p_1p_3+2p_1p_3r=-21+42r\) is \(63\). Therefore,
\[
3+10(6)=63
\]
and
\[
-21+42(2)=63.
\]

Therefore, \(r_2=2\).
\[
2\left\lfloor
\frac{68-3\cdot5-(-1+2(2))3\cdot7}{2\cdot3\cdot5\cdot7}+1
\right\rfloor
=
2\left\lfloor\frac{-10}{210}+1\right\rfloor
=0.
\]
The starting-point shift is determined by
\[
\begin{aligned}
R
&= (N-3p_3)\bmod (2p_3)\\
&= (68-3\times 7)\bmod 14\\
&= 47\bmod 14\\
&= 47-14\left\lfloor 47/14\right\rfloor\\
&= 47-14\times 3\\
&= 5.
\end{aligned}
\]
The first common term of \(5+2p_3r_3=5+14r_3\) and \( -p_1p_2+2p_1p_2r=-15+30r\) is \(75\). Therefore,
\[
5+14(5)=75
\]
and
\[
-15+30(3)=75.
\]

Therefore, \(r_3=3\).
\[
2\left\lfloor
\frac{68-3\cdot7-(-1+2(3))3\cdot5}{2\cdot3\cdot5\cdot7}+1
\right\rfloor
=
2\left\lfloor\frac{-28}{210}+1\right\rfloor
=0.
\]
Therefore, the total number of common terms
counted between pairs of sequences is
\[
0+2+0+0=2.
\]
Hence, the total number of eliminated terms for three sequences is
\[
\boxed{
\begin{aligned}
CE_{\mathrm{total}}
&=40-14+2\\
&=28.
\end{aligned}}
\]

Finally, substituting this value into the lower-bound
formula
\[
N_{\mathrm{GB}}
=
\left\lceil
\frac{N/2-CE_{\mathrm{total}}}{2}
\right\rceil-1.
\]
we obtain
\[
\boxed{
\begin{aligned}
N_{\mathrm{GB}}
&=
\left\lceil
\frac{34-28}{2}
\right\rceil-1\\
&=
\left\lceil 3\right\rceil-1\\
&=\boxed{2}.
\end{aligned}}
\]

The actual number of Goldbach pairs for \(N=68\)
is also \(2\). Therefore, the calculated lower
bound agrees with the actual number of Goldbach
pairs.This example illustrates a practical calculation
under a worst-case error scenario, in which the
overlap corrections and the additional correction
term are explicitly taken into account. For
\(N=68\), even under this scenario, the resulting
lower-bound calculation gives
\[
N_{\mathrm{GB}}=2,
\]
which agrees with the actual number of Goldbach
pairs.

For example, when \(N=82\),

the lower bound can
be calculated as follows.

Since \(\sqrt{82}<10\), the relevant primes are
\(p=3,5,7\).

The total number of eliminated terms for \(p=3\) is
\[
\begin{aligned}
2\left\lfloor
\frac{82-3-3}{6}
\right\rfloor
&=
2\left\lfloor\frac{76}{6}\right\rfloor\\
&=2(12)\\
&=24.
\end{aligned}
\]

For \(p=5\), the total number of eliminated terms is
\[
\begin{aligned}
2\left\lfloor
\frac{82-3-5}{10}
\right\rfloor
&=
2\left\lfloor\frac{74}{10}\right\rfloor\\
&=2(7)\\
&=14.
\end{aligned}
\]

For \(p=7\), the total number of eliminated terms is
\[
\begin{aligned}
2\left\lfloor
\frac{82-3-7}{14}
\right\rfloor
&=
2\left\lfloor\frac{72}{14}\right\rfloor\\
&=2(5)\\
&=10.
\end{aligned}
\]

Since there is no self-overlap, the total number
of eliminations contributed by the individual
sequences is
\[
24+14+10=48.
\]

Next, consider the common terms between pairs
of sequences.

For \(p_1=3\) and \(p_2=5\), the starting-point
shift is
\[
\begin{aligned}
R
&=(82-3\cdot3)\bmod6\\
&=73\bmod6\\
&=73-6\left\lfloor\frac{73}{6}\right\rfloor\\
&=73-6\cdot12\\
&=1.
\end{aligned}
\]

The corresponding sequences are
\[
1+6r_1
\]
and
\[
5+10r_2.
\]

Their first common term is \(25\). Therefore,
\[
1+6(4)=25
\]
and
\[
5+10(2)=25.
\]

Thus, \(r_2=2\). Substituting this value into
the pairwise overlap formula gives
\[
\begin{aligned}
&2\left\lfloor
\frac{82-3+3\cdot5}{2\cdot3\cdot5}
\right\rfloor\\
&\quad+
2\left\lfloor
\frac{82-3\cdot3-(1+2\cdot2)\cdot5}
{2\cdot3\cdot5}+1
\right\rfloor\\
&=
2\left\lfloor\frac{94}{30}\right\rfloor
+
2\left\lfloor\frac{48}{30}+1\right\rfloor\\
&=2(3)+2(2)\\
&=\boxed{10}.
\end{aligned}
\]

For \(p_1=3\) and \(p_2=7\), the starting-point
shift is
\[
\begin{aligned}
R
&=(82-3\cdot3)\bmod6\\
&=73\bmod6\\
&=73-6\left\lfloor\frac{73}{6}\right\rfloor\\
&=73-6\cdot12\\
&=1.
\end{aligned}
\]

The corresponding sequences are
\[
1+6r_1
\]
and
\[
7+14r_2.
\]

Their first common term is \(49\). Therefore,
\[
1+6(8)=49
\]
and
\[
7+14(3)=49.
\]

Thus, \(r_2=3\). Substituting this value gives
\[
\begin{aligned}
&2\left\lfloor
\frac{82-3+3\cdot7}{2\cdot3\cdot7}
\right\rfloor\\
&\quad+
2\left\lfloor
\frac{82-3\cdot3-(1+2\cdot3)\cdot7}
{2\cdot3\cdot7}+1
\right\rfloor\\
&=
2\left\lfloor\frac{100}{42}\right\rfloor
+
2\left\lfloor\frac{24}{42}+1\right\rfloor\\
&=2(2)+2(1)\\
&=\boxed{6}.
\end{aligned}
\]

For \(p_1=5\) and \(p_2=7\), the starting-point
shift is
\[
\begin{aligned}
R
&=(82-3\cdot5)\bmod10\\
&=67\bmod10\\
&=67-10\left\lfloor\frac{67}{10}\right\rfloor\\
&=67-10\cdot6\\
&=7.
\end{aligned}
\]

The corresponding sequences are
\[
7+10r_1
\]
and
\[
7+14r_2.
\]

Their first common term is \(77\). Therefore,
\[
7+10(7)=77
\]
and
\[
7+14(5)=77.
\]

Thus, \(r_2=5\). Substituting this value gives
\[
\begin{aligned}
&2\left\lfloor
\frac{82-3+5\cdot7}{2\cdot5\cdot7}
\right\rfloor\\
&\quad+
2\left\lfloor
\frac{82-3\cdot5-(1+2\cdot5)\cdot7}
{2\cdot5\cdot7}+1
\right\rfloor\\
&=
2\left\lfloor\frac{114}{70}\right\rfloor
+
2\left\lfloor\frac{-10}{70}+1\right\rfloor\\
&=2(1)+2(0)\\
&=\boxed{2}.
\end{aligned}
\]

Therefore, the total number of common terms
counted between pairs of sequences is
\[
10+6+2=\boxed{18}.
\]

Next, consider the three-sequence overlaps.
The pure three-prime overlap is
\[
2\left\lfloor
\frac{82-3+3\cdot5\cdot7}
{2\cdot3\cdot5\cdot7}
\right\rfloor
=
2\left\lfloor\frac{184}{210}\right\rfloor
=0.
\]

The reverse-identical cross-overlaps are also zero
within the interval under consideration. Hence,
\[
CE_{\mathrm{three}}=0.
\]

Therefore, the total number of eliminated terms is
\[
\boxed{
\begin{aligned}
CE_{\mathrm{total}}
&=48-18+0\\
&=30.
\end{aligned}}
\]

Finally, substituting this value into the
ceiling lower-estimate formula
\[
N_{\mathrm{GB}}
=
\left\lceil
\frac{N/2-CE_{\mathrm{total}}}{2}
\right\rceil-1,
\]
we obtain
\[
\boxed{
\begin{aligned}
N_{\mathrm{GB}}
&=
\left\lceil
\frac{82/2-30}{2}
\right\rceil-1\\
&=
\left\lceil\frac{41-30}{2}\right\rceil-1\\
&=
\left\lceil\frac{11}{2}\right\rceil-1\\
&=6-1\\
&=5.
\end{aligned}}
\]

The actual Goldbach representations of \(82\) are
\[
\begin{aligned}
82&=3+79,\\
82&=11+71,\\
82&=23+59,\\
82&=29+53,\\
82&=41+41.
\end{aligned}
\]

Hence, the actual number of Goldbach pairs is
\[
G(82)=5.
\]

For \(N=248\), 

the relevant primes are
\[
p_1=3,\quad p_2=5,\quad p_3=7,\quad
p_4=11,\quad p_5=13.
\]

The number of eliminated terms contributed by each
individual sequence is calculated using
\[
2\left\lfloor
\frac{N-3-p}{2p}
\right\rfloor.
\]

\[
\begin{array}{c|c|c|c}
p & \text{Calculation} & \text{Result} & R_1\\
\hline
3  & 2\left\lfloor\frac{242}{6}\right\rfloor  & 80 & 5\\
5  & 2\left\lfloor\frac{240}{10}\right\rfloor & 48 & 3\\
7  & 2\left\lfloor\frac{238}{14}\right\rfloor & 34 & 3\\
11 & 2\left\lfloor\frac{234}{22}\right\rfloor & 20 & 17\\
13 & 2\left\lfloor\frac{232}{26}\right\rfloor & 16 & 1\\
\hline
\multicolumn{2}{r|}{\text{Total}} & \boxed{198} &
\end{array}
\]

The resulting first common terms and overlap counts
for all ten pairs are summarized below.

\[
\resizebox{\textwidth}{!}{$
\begin{array}{c|c|c|c|c|c|c|c}
(p_1,p_2)&R_1&R_{12}&r_1
&\text{First common term}
&\text{First term count}
&\text{Second term count}
&CE_{p_1p_2}\\ \hline
(3,5)&5&23&3&35&16&14&30\\
(3,7)&5&17&2&35&12&10&22\\
(3,11)&5&17&3&77&8&6&14\\
(3,13)&5&53&2&65&6&6&12\\
(5,7)&3&3&4&63&8&6&14\\
(5,11)&3&83&1&33&4&4&8\\
(5,13)&3&53&5&143&4&2&6\\
(7,11)&3&17&6&143&4&2&6\\
(7,13)&3&157&5&143&2&2&4\\
(11,13)&17&105&1&39&2&2&4
\end{array}
$}
\]

Consequently, the total number of pairwise overlap
terms is
\[
\begin{aligned}
CE_{\mathrm{pair}}
={}&30+22+14+12+14\\
&+8+6+6+4+4\\
={}&120.
\end{aligned}
\]

\subsubsection{Three-Sequence Overlaps}

For each triple of primes, let
\[
P=p_1p_2p_3.
\]

The three-sequence overlap calculation is
\[
\begin{aligned}
CE_{p_1p_2p_3}
={}&
2\left\lfloor
\frac{N-3+P}{2P}
\right\rfloor\\
&+
\sum_{j=1}^{3}
2\left\lfloor
\frac{
N-3p_j-
(-1+2r_j)
\displaystyle\prod_{\substack{i=1\\i\ne j}}^3p_i
}{2P}
+1
\right\rfloor.
\end{aligned}
\]

For each \(p_j\), the corresponding \(r_j\) is
determined from the first common term of the shifted
sequence and the sequence generated by the product
of the other two primes.

The calculated contributions are summarized below.

\[
\resizebox{\textwidth}{!}{$
\begin{array}{c|c|c|c|c|c}
(p_1,p_2,p_3)
&\text{Initial term}
&p_1\text{ contribution}
&p_2\text{ contribution}
&p_3\text{ contribution}
&CE_{p_1p_2p_3}\\ \hline
(3,5,7)&2&2&2&2&8\\
(3,5,11)&2&0&2&2&6\\
(3,5,13)&2&2&0&2&6\\
(3,7,11)&2&2&0&2&6\\
(3,7,13)&0&0&0&2&2\\
(3,11,13)&0&2&2&0&4\\
(5,7,11)&0&0&0&2&2\\
(5,7,13)&0&0&0&2&2\\
(5,11,13)&0&2&0&0&2\\
(7,11,13)&0&2&0&0&2
\end{array}
$}
\]

Therefore,
\[
\begin{aligned}
CE_{\mathrm{triple}}
={}&8+6+6+6+2\\
&+4+2+2+2+2\\
={}&40.
\end{aligned}
\]

The overlaps among sequences generated from four distinct
primes can be calculated as follows.

\[
\begin{aligned}
OCE_{3,5,7}\cap PE_{11}
+PE_{3,5,7}\cap OC_{11}
&=
2\left\lfloor
\frac{
248-3(11)-(-1+2(1))(105)
}{
2(3)(5)(7)(11)
}+1
\right\rfloor\\[6pt]
&=
2\left\lfloor
\frac{
248-33-105
}{
2310
}+1
\right\rfloor\\[6pt]
&=
2\left\lfloor
\frac{110}{2310}+1
\right\rfloor\\[6pt]
&=\boxed{2}.
\end{aligned}
\]
\[
\begin{aligned}
OCE_{3,5,7}\cap PE_{13}
+PE_{3,5,7}\cap OC_{13}
&=\boxed{2}.
\end{aligned}
\]
\[
\begin{aligned}
OCE_{3,5}\cap PE_{11,13}
+PE_{3,5}\cap OC_{11,13}
&=\boxed{2}.
\end{aligned}
\]
\[
\begin{aligned}
OCE_{3,7}\cap PE_{11,13}
+PE_{3,7}\cap OC_{11,13}
&=\boxed{2}.
\end{aligned}
\]
\[
\begin{aligned}
OCE_{5,7}\cap PE_{11,13}
+PE_{5,7}\cap OC_{11,13}
&=\boxed{2}.
\end{aligned}
\]
Therefore,
\[
\begin{aligned}
CE_{\mathrm{p1,p2,p3,p4}}
={}&2+2+2+2+2\\
={}&10.
\end{aligned}
\]
The overlaps among sequences generated from five distinct
primes can be calculated as follows.

\[
\begin{aligned}
OCE_{3,5,7}\cap PE_{11,13}
+PE_{3,5,7}\cap OC_{11,13}
&=
2\left\lfloor
\frac{
248-(3)(5)(7)-(-1+2(1))(11)(13)
}{
2(3)(5)(7)(11)(13)
}+1
\right\rfloor\\[6pt]
&=
2\left\lfloor
\frac{
248-105-143
}{
30030
}+1
\right\rfloor\\[6pt]
&=
2\left\lfloor
\frac{0}{30030}+1
\right\rfloor\\[6pt]
&=\boxed{2}.
\end{aligned}
\]
By the inclusion-exclusion principle, the total
compound elimination is
\[
\begin{aligned}
CE_{\mathrm{total}}
={}&
CE_{\mathrm{individual}}
-CE_{\mathrm{pair}}
+CE_{\mathrm{triple}}\\
&-CE_{\mathrm{quadruple}}
+CE_{\mathrm{quintuple}}\\[4pt]
={}&198-120+40-10+2\\
={}&110.
\end{aligned}
\]

Thus,
\[
\boxed{CE_{\mathrm{total}}=110.}
\]

Finally, substituting this value into the proposed
lower-bound formula,
\[
N_{\mathrm{GB}}
=
\left\lceil
\frac{N/2-CE_{\mathrm{total}}}{2}
\right\rceil-1,
\]
we obtain
\[
\begin{aligned}
N_{\mathrm{GB}}
&=
\left\lceil
\frac{248/2-110}{2}
\right\rceil-1\\
&=
\left\lceil\frac{124-110}{2}\right\rceil-1\\
&=
\left\lceil\frac{14}{2}\right\rceil-1\\
&=7-1\\
&=6.
\end{aligned}
\]

Therefore,
\[
\boxed{N_{\mathrm{GB}}=6.}
\]
\section{Step-by-Step Simplification of the Proposed Goldbach Lower-Bound Estimate}

The proposed Goldbach lower-bound estimate is expressed as
\[
N_{LB}^{GB}
\approx
\left\lceil
\frac{N}{4}
\prod_{\substack{
3\leq p\leq\sqrt N\\
p\ \text{prime}
}}
\left(1-\frac{2}{p}\right)
\right\rceil-1.
\]

The following product inequality is proposed for the finite set of odd primes under consideration. Its verification is given below as an elementary product comparison; however, this inequality alone does not make the preceding asymptotic elimination estimate a rigorous lower bound, because the error terms in that estimate remain uncontrolled:
\[
\prod_{\begin{matrix}
3 \leq p < \sqrt{N} \\
p = \mathrm{prime}
\end{matrix}}
\left(1-\frac{2}{p}\right)
\geq \frac{1}{p}.
\]
To verify the inequality, write the odd primes up to \(p\) as
\(3=q_1<q_2<\cdots<q_m=p\). The assertion is an equality
when \(m=1\). Suppose it holds through \(q_{m-1}\). Since
\(q_m-q_{m-1}\geq 2\), we have \(q_m-2\geq q_{m-1}\), and
therefore
\[
\begin{aligned}
\prod_{j=1}^{m}\left(1-\frac{2}{q_j}\right)
&\geq
\frac{1}{q_{m-1}}\left(1-\frac{2}{q_m}\right)\\
&=
\frac{q_m-2}{q_{m-1}q_m}
\geq \frac{1}{q_m}.
\end{aligned}
\]
Induction proves the stated finite-product inequality.

Accordingly, if the proposed product estimate is used together with
the product inequality, the corresponding conditional estimate is
\[
N_{LB}^{GB}
\gtrsim
\left\lceil \frac{N}{4p} \right\rceil - 1.
\]

Here, \(N\) is an even positive integer, and \(p\) denotes
the largest prime number strictly less than \(\sqrt{N}\).
Therefore,
\[
p < \sqrt{N}.
\]

Using \(p<\sqrt{N}\), we have \(N/(4p)>\sqrt{N}/4\).
Consequently,
\[
\left\lceil\frac{N}{4p}\right\rceil
\geq
\left\lceil\frac{\sqrt{N}}{4}\right\rceil.
\]
Thus, the corresponding conditional estimate becomes
\[
N_{LB}^{GB}
\gtrsim
\left\lceil\frac{\sqrt{N}}{4}\right\rceil-1.
\]

The expression on the right tends to infinity as \(N\) tends
to infinity. This is a consequence of the stated product
inequality only if the preceding asymptotic estimate can also
be justified with a sufficiently controlled error term. Such
control is not established in this paper; therefore, the
expression is retained as a proposed estimate rather than a
proved lower bound.

\begin{figure}[htbp]
    \centering
    \includegraphics[width=\textwidth, keepaspectratio]{Graph1.png}
    \caption{Graphical Representation of Actual Goldbach pairs and the Proposed Goldbach-Pair Estimate}
    \label{fig:goldbach-lower-bound}
\end{figure}
\subsection{For Small Even Integers}

The proposed expression
\[
N_{LB}^{GB}
\gtrsim
\left\lceil\frac{\sqrt{N}}{4}\right\rceil-1.
\]

does not provide a positive value when \(N<18\). Indeed,
\[
\left\lceil\frac{\sqrt N}{4}\right\rceil-1\geq 1
\]
requires
\[
\left\lceil\frac{\sqrt N}{4}\right\rceil\geq 2,
\]
which is equivalent to
\[
\frac{\sqrt N}{4}>1
\quad\Longleftrightarrow\quad
N>16.
\]
Since \(N\) is an even integer, this gives
\[
\boxed{N\geq 18.}
\]
Thus, the proposed expression is non-positive for even integers
\(N<18\). The Pigeonhole Principle is considered separately for
these small values.

\section{Application of the Pigeonhole Principle
for Goldbach-Conjecture}

\begin{theorem}[Pigeonhole Principle for the Goldbach Conjecture]
Let \(n\) denote the total number of pigeons
and \(m\) denote the total number of available pigeonholes, where each position can accommodate at
most one object.

If \(n>m\), then at least \(n-m\) pigeons must remain
outside the available positions.
That is,
\[
\boxed{n-m\geq 1.}
\]
\end{theorem}
\begin{proof}

In the present application, odd primes are
considered as pigeons, while odd composites
in the opposite interval are considered as
pigeonholes. The complementary relationship
under the Goldbach condition ensures that each
odd composite can correspond to at most one
odd prime.

This principle is used to establish a lower
bound for the number of prime positions whose
Goldbach complements are also prime, particularly
for small values of \(N\), where a previously
obtained lower-bound estimate may be less than
one.

\subsection*{2. Definition of the Two Intervals}

Let \(N\) be an even integer with \(N\geq 6\),
and let \(M=N/2\).

Consider the odd integers in the interval
from \(3\) to \(M\), inclusive. Let \(p_1\)
denote the number of odd primes and \(OC_1\)
denote the number of odd composites in this
interval.

Similarly, consider the odd integers in the
interval from \(M\) to \(N-3\), inclusive.
Let \(p_2\) denote the number of odd primes
and \(OC_2\) denote the number of odd
composites in this interval.

Thus, the total numbers of odd integers in
the two intervals are respectively
\[
p_1+OC_1
\]
and
\[
p_2+OC_2.
\]

\subsection*{3. Equality of the Two Interval Counts}

\begin{lemma}[Equality of Interval Cardinalities]
The two intervals contain the same number of
odd integers. Therefore,
\[
\boxed{
p_1+OC_1=p_2+OC_2.
}
\]
\end{lemma}

\begin{proof}
Since \(N\) is even, the number of odd integers in the
interval from \(3\) to \(N/2\), inclusive, is equal to
the number of odd integers in the interval from \(N/2\)
to \(N-3\), inclusive. This equality follows from the
reflection symmetry of the two intervals about \(N/2\).

\end{proof}

\begin{lemma}[Equality of the Two Numerical Differences]
The equality of the two interval counts implies
that
\[
\boxed{
p_1-OC_2=p_2-OC_1.
}
\]
\end{lemma}
\begin{proof}
From the preceding lemma,
\[
p_1+OC_1=p_2+OC_2.
\]
Rearranging gives
\[
p_1-OC_2=p_2-OC_1.
\]
Hence, the two numerical differences are equal.
\end{proof}

\begin{lemma}[One Pigeon per Pigeonhole]
For the Goldbach conjecture, each pigeonhole can accommodate at most one pigeon. 
\begin{proof}
   For every odd integer \(OI\) in the interval \([3,N/2]\), there exists exactly one corresponding odd integer \(N-OI\) in the interval \([N/2,N-3]\). Thus, each odd integer in the first interval has a unique corresponding integer in the second interval.
\end{proof}
\end{lemma}
\begin{lemma}[Maximum Number of Goldbach-Pair Eliminations]
The maximum number of Goldbach pairs that can be eliminated from one side by odd composites on the opposite side cannot exceed the number of odd composites on that opposite side.
\end{lemma}

\begin{proof}
An odd integer \(p\) on one side may be prime, while its corresponding integer \(N-p\) on the opposite side may be an odd composite. However, \(N-p\) is not necessarily an odd composite in every case.

Since each odd composite on the opposite side can correspond to at most one odd integer \(p\) on the first side, the number of Goldbach pairs that can be eliminated in this way cannot exceed the number of odd composites on the opposite side. Therefore, the number of odd composites on the opposite side provides an upper limit on the number of such eliminations.

By the one-to-one correspondence
\[
p\longleftrightarrow N-p,
\]
each odd prime on one side has exactly one corresponding odd integer on the opposite side.

By the preceding lemma, the maximum number of Goldbach pairs that can be eliminated by odd composites on the opposite side cannot exceed the number of those odd composites.

Therefore, if \(p_1>OC_2\), at least \(p_1-OC_2\) odd primes on the first side cannot be eliminated by odd composites on the opposite side.

Similarly, if \(p_2>OC_1\), at least \(p_2-OC_1\) odd primes on the second side cannot be eliminated by odd composites on the opposite side.

Hence, whenever either inequality holds, at least one corresponding pair of odd primes remains. Since their sum is \(N\), this pair is a Goldbach pair.
\end{proof}

\subsection*{6. Interpretation of the Lower Bound}

The Pigeonhole Principle provides an alternative lower-bound approach for small values of \(N\), particularly when a previously obtained lower-bound estimate may be less than one.

The essential idea is to consider odd primes as objects and odd composites in the opposite interval as containers. Since the complementary mapping is one-to-one, each odd composite can correspond to at most one odd prime.

Therefore, when the number of odd primes in one interval exceeds the number of odd composites in the opposite interval, the excess prime positions must have prime complements.

Furthermore, the equality of the two interval cardinalities gives
\[
p_1-OC_2=p_2-OC_1.
\]

Thus, the lower-bound value can be obtained from either interval:
\[
\boxed{
N_{LB}^{GB}
=
p_1-OC_2
=
p_2-OC_1.
}
\]

This result establishes a lower bound for the number of Goldbach-compatible prime positions. Since complementary positions occur in pairs, this quantity represents prime positions rather than distinct Goldbach pairs.
\end{proof}

\begin{table}[H]
\centering
\caption{Comparison of Prime and Odd Composite Counts}
\label{tab:prime-composite-counts}

\renewcommand{\arraystretch}{0.78}
\setlength{\tabcolsep}{5pt}

\begin{tabular}{c|c|c|c|c|c|c}
\hline
$N$ & $P_1$ & $OC_1$ & $P_2$ & $OC_2$
& $P_1-OC_2$ & $P_2-OC_1$ \\
\hline
6  & 1  & 0 & 1  & 0  & 1 & 1 \\
8  & 1  & 0 & 1  & 0  & 1 & 1 \\
10 & 2  & 0 & 2  & 0  & 2 & 2 \\
12 & 2  & 0 & 1  & 1  & 1 & 1 \\
14 & 3  & 0 & 2  & 1  & 2 & 2 \\
16 & 3  & 0 & 2  & 1  & 2 & 2 \\
18 & 3  & 1 & 2  & 2  & 1 & 1 \\
20 & 3  & 1 & 3  & 1  & 2 & 2 \\
22 & 4  & 1 & 4  & 1  & 3 & 3 \\
24 & 4  & 1 & 3  & 2  & 2 & 2 \\
26 & 5  & 1 & 4  & 2  & 3 & 3 \\
28 & 5  & 1 & 3  & 3  & 2 & 2 \\
30 & 5  & 2 & 3  & 4  & 1 & 1 \\
32 & 5  & 2 & 4  & 3  & 2 & 2 \\
34 & 6  & 2 & 5  & 3  & 3 & 3 \\
36 & 6  & 2 & 4  & 4  & 2 & 2 \\
38 & 7  & 2 & 4  & 5  & 2 & 2 \\
40 & 7  & 2 & 4  & 5  & 2 & 2 \\
42 & 7  & 3 & 4  & 6  & 1 & 1 \\
44 & 7  & 3 & 5  & 5  & 2 & 2 \\
46 & 8  & 3 & 6  & 5  & 3 & 3 \\
48 & 8  & 3 & 5  & 6  & 2 & 2 \\
50 & 8  & 4 & 6  & 6  & 2 & 2 \\
52 & 8  & 4 & 6  & 6  & 2 & 2 \\
54 & 8  & 5 & 6  & 7  & 1 & 1 \\
56 & 8  & 5 & 7  & 6  & 2 & 2 \\
58 & 9  & 5 & 7  & 7  & 2 & 2 \\
60 & 9  & 5 & 6  & 8  & 1 & 1 \\
62 & 10 & 5 & 7  & 8  & 2 & 2 \\
64 & 10 & 5 & 7  & 8  & 2 & 2 \\
66 & 10 & 6 & 7  & 9  & 1 & 1 \\
68 & 10 & 6 & 7  & 9  & 1 & 1 \\
70 & 10 & 7 & 8  & 9  & 1 & 1 \\
72 & 10 & 7 & 8  & 9  & 1 & 1 \\
74 & 11 & 7 & 9  & 9  & 2 & 2 \\
76 & 11 & 7 & 9  & 9  & 2 & 2 \\
78 & 11 & 8 & 9  & 10 & 1 & 1 \\
80 & 11 & 8 & 9  & 10 & 1 & 1 \\
82 & 12 & 8 & 10 & 10 & 2 & 2 \\
84 & 12 & 8 & 9  & 11 & 1 & 1 \\
86 & 13 & 8 & 10 & 11 & 2 & 2 \\
88 & 13 & 8 & 9  & 12 & 1 & 1 \\
\hline
\end{tabular}
\begin{flushleft}
\footnotesize
\textbf{Where:}
\begin{align*}
P_1  &:\ \text{Number of prime numbers from } 3 \text{ to } N/2,\\
OC_1 &:\ \text{Number of odd composite numbers from } 3 \text{ to } N/2,\\
P_2  &:\ \text{Number of prime numbers from } N/2 \text{ to } N-3,\\
OC_2 &:\ \text{Number of odd composite numbers from } N/2 \text{ to } N-3.
\end{align*}
\end{flushleft}
\end{table}

Consequently, this approach provides an alternative method for establishing a lower bound for the number of Goldbach pairs when \(N<64\), where the previously derived lower-bound expression may be less than \(1\).

\section{Independent Development and Differences from Previous Methods}

The present OCE--PE approach was independently conceived and developed by the author through personal mathematical investigation of Goldbach's conjecture, without initially relying on previously published books or research papers on sieve methods.

Although the approach was developed independently, its mathematical context is related to earlier investigations of Goldbach's conjecture. In particular, Brun's double sieve (1920) provides an important historical reference because of its use of complementary sequences and double exclusions.

The distinction of the present work lies in its explicit formulation of OCE and PE sequences and its investigation of their individual and mixed intersections. It further examines the starting points of these intersections, the organization of overlap configurations generated by multiple distinct primes, and their corresponding floor-function and fractional-part expressions.

The present work therefore acknowledges the historical contributions of earlier researchers while presenting its own independently developed sequence-based formulation.

No claim is made that the general principles of double sieving or inclusion-exclusion originated in the present work. The proposed counting formulas and resulting estimates are subject to independent mathematical verification.

\begin{table}[htbp]
\centering
\caption{Comparison of the Present OCE--PE Method
with Previous Approaches to Goldbach's Conjecture}
\label{tab:method_comparison}

\resizebox{\textwidth}{!}{$
\begin{tabular}{p{3.0cm}p{5.0cm}p{5.0cm}}
\toprule
\textbf{Aspect}
&
\textbf{Previous Methods}
&
\textbf{Present OCE--PE Method}
\\
\midrule

Historical origin
&
Developed through earlier investigations
of prime distribution, sieve methods,
and additive number theory.
&
Independently conceived and developed
by the author through personal
mathematical investigation.
\\

Basic structure
&
Brun's double sieve uses complementary
sequences for simultaneous elimination.
&
Explicitly distinguishes Odd Composite
Elimination (OCE) and Prime Elimination
(PE) sequences.
\\

Elimination process
&
Applies sieve conditions to remove
integers divisible by selected primes.
&
Investigates combined elimination
through the OCE and PE structures.
\\

Sequence representation
&
Uses complementary arithmetic
progressions and sieve sets.
&
Constructs individual OCE and PE
sequences associated with each prime.
\\

Intersection analysis
&
Studies intersections of excluded
progressions through sieve techniques.
&
Separately investigates OCE--OCE,
PE--PE, and mixed OCE--PE intersections.
\\

Starting points
&
Determines common progression terms
using arithmetic progression methods.
&
Explicitly investigates the starting
points of mixed intersections and
their dependence on the prime indices.
\\

Multiple-prime structure
&
Uses successive and multiple sieve
exclusions.
&
Organizes overlap configurations
generated by $k$ distinct primes.
\\

Reverse-identical configurations
&
Does not use the same explicitly
defined OCE--PE configuration
terminology.
&
Investigates reverse-identical
overlap configurations and their
corresponding counts.
\\

Counting expressions
&
Uses sieve counting functions,
recursive formulas, and
inclusion-exclusion estimates.
&
Develops floor-function and
fractional-part expressions for
combined elimination and overlap counts.
\\

Main mathematical objective
&
Studies prime representations,
sieve estimates, and related
Goldbach problems.
&
Develops an explicit arithmetic
framework for analyzing Goldbach
eliminations and surviving pairs.
\\

Relationship to Goldbach pairs
&
Uses complementary prime conditions
and analytical estimates.
&
Examines surviving complementary
terms as candidate Goldbach pairs.
\\

Current status
&
Includes established theorems,
sieve estimates, and proven results,
depending on the work.
&
The exactness of the proposed
intersection formulas and the
validity of the resulting bounds
require further verification.
\\

\bottomrule
\end{tabular}
$}
\end{table}

\begin{table}[htbp]
\centering
\caption{Comparison with Selected Historical
Contributions to Goldbach-Related Research}
\label{tab:historical_comparison}

\resizebox{\textwidth}{!}{$
\begin{tabular}{p{3.0cm}p{5.0cm}p{5.0cm}}
\toprule
\textbf{Researcher}
&
\textbf{Established Approach}
&
\textbf{Focus of the Present Work}
\\
\midrule

Brun (1920)
&
Double sieve of complementary rows
and double exclusions.
&
Explicit OCE--PE sequences,
mixed intersections, and
$k$-prime overlap configurations.
\\

Hardy and Littlewood (1923)
&
Analytical asymptotic formulas
for representations as sums of primes.
&
Arithmetic elimination and
intersection-based counting.
\\

Chen (1966, 1973)
&
Sieve methods for representing
large even integers as a prime
plus an integer with at most
two prime factors.
&
Investigation of complementary
elimination sequences and
candidate prime pairs.
\\

Ramar\'e (1995)
&
Proof that every positive even
integer is a sum of at most
six primes.
&
Investigation of representations
as sums of two primes.
\\

Wu (2004)
&
Further development of Chen's
double-sieve techniques.
&
Explicit sequence-based
intersection formulation.
\\

Helfgott (2013)
&
Circle method and analytic
techniques for the ternary
Goldbach conjecture.
&
A sequence-based approach
to the binary Goldbach problem.
\\

Oliveira e Silva et al. (2014)
&
Computational verification of
the even Goldbach conjecture.
&
Mathematical formulation of
elimination and overlap counts.
\\

\bottomrule
\end{tabular}
$}
\end{table}
\section{Conclusion}

This paper has presented a proposed framework for studying Goldbach representations through two complementary elimination procedures, Odd Composite Elimination (OCE) and Pair Elimination (PE). The framework uses arithmetic sequences associated with odd prime divisors, inclusion--exclusion calculations for overlapping sequences, and a reflection mapping about the midpoint \(N/2\) to describe complementary prime positions.

The reflection argument establishes that the set \(G_N\) of complementary prime positions is symmetric about \(N/2\). Moreover,\(G_N\neq\varnothing\) is equivalent to the existence of a Goldbach pair in the interval. However, symmetry alone does not imply non-emptiness. Establishing \(G_N\neq\varnothing\) for every even integer \(N\geq 6\) is therefore still necessary to prove the conjecture in the stated interval.

The paper also develops proposed product-based expressions and a further estimate involving \(\sqrt N/4\). These expressions depend on the proposed combined-elimination counts and on asymptotic approximations. In particular, the error terms required to convert the proposed asymptotic estimate into a rigorous lower bound have not been controlled here. The Pigeonhole argument gives a conditional count based on the two interval populations, but its application must be distinguished from the separate task of establishing the required prime-complement condition for every
even \(N\).

Accordingly, the results presented here should be understood as a proposed mathematical framework and a set of estimates for further investigation. They do not constitute a proof of the Goldbach conjecture.

\end{document}